\documentclass[11pt,a4paper]{article}
\usepackage[top=27mm,bottom=26mm,left=29mm,right=29mm,headheight=14pt,headsep=13pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[protrusion=false,expansion=false]{microtype}
\DisableLigatures{encoding = T1}
\pdfglyphtounicode{vextendsingle}{23D0}
\pdfglyphtounicode{slashBig}{002F}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{hatwide}{0302}
\pdfglyphtounicode{hatwider}{0302}
\pdfglyphtounicode{tildewide}{0303}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{mapsto}{007C}
\pdfglyphtounicode{Delta}{0394}
\pdfglyphtounicode{tfm:msbm10/E}{1D53C}
\pdfglyphtounicode{tfm:msbm10/F}{1D53D}
\pdfglyphtounicode{tfm:msbm10/P}{2119}
\pdfglyphtounicode{tfm:msbm10/R}{211D}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bardbl}{2016}
\pdfglyphtounicode{perpendicular}{27C2}
\pdfglyphtounicode{openbullet}{2218}
\pdfglyphtounicode{periodcentered}{22C5}
\AtBeginDocument{\setlength{\topsep}{6pt plus 2pt minus 3pt}}
\usepackage{xcolor,booktabs,tabularx,array,fancyhdr,needspace}
\usepackage[shortlabels]{enumitem}
\usepackage[hyperfootnotes=false]{hyperref}
\definecolor{navy}{HTML}{17354E}
\definecolor{link}{HTML}{135C72}
\definecolor{graytext}{HTML}{415464}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
  pdftitle={Uniform stability for bilinear measurements from four Walsh bases},
  pdfauthor={Rui Hao},
  pdfsubject={Finite-dimensional bilinear responses, rank-one measurements and restricted stability},
  pdfkeywords={Walsh transform, bilinear measurements, rank-one sensing, random permutations, restricted stability},
  bookmarksnumbered=true,bookmarksopen=false}
\allowdisplaybreaks[1]
\setlist{nosep,leftmargin=1.9em,topsep=4pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-3.1ex \@plus -.8ex \@minus -.2ex}{1.35ex \@plus .2ex}
  {\normalfont\large\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-2.5ex \@plus -.6ex \@minus -.2ex}{.9ex \@plus .2ex}
  {\normalfont\normalsize\bfseries\color{navy}}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\fro}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\rbar}[1]{\overline{#1}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}
\newcommand{\cJ}{\mathcal J}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\rightsnotice}{No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\color{navy}\bfseries\fontsize{19}{23}\selectfont
Uniform stability for bilinear measurements\\[2pt]
from four Walsh bases\par}
\vspace{10pt}
{\large Rui Hao\par}
\vspace{3pt}
{\small\color{graytext}27 December 2026\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Rights notice.} \rightsnotice}
\endgroup
\vspace{3pt}
\begin{abstract}
A bilinear sensor returns the product of two real linear forms with the same
ternary coefficient vector. We construct \(8n\) such sensors from four independent
signed column permutations of a Walsh matrix and a single random permutation
of their \(4n\) rows. For \(n=2^d\), the mean absolute measurement of a symmetric
matrix \(H\) is comparable to its Frobenius norm whenever \(H\) vanishes on
\(U^\perp\times U^\perp\) for a two-plane \(U\) supported on at most
\(\max\{2,\lfloor\sqrt d/2\rfloor\}\) coordinates. With probability tending to one,
the same absolute constants work for every such plane and its entire
\((2n-1)\)-dimensional space of matrices. The mixed terms can involve all
coordinates. We prove a rank criterion for the limiting spectrum of auxiliary
equations and use the conditional law of the original permutation to detect
the remaining directions. The construction uses \(8n\) products and
\(O(n\log n)\) additions and subtractions.
\end{abstract}

\section{The measurement model and the uniform bound}\label{sec:intro}

For \(u,v\in\R^n\), the symmetric part of the bilinear response is
\[
 G(u,v)=u\odot v=\tfrac12(uv^\T+vu^\T).
\]
A sensor with coefficients \(a\in\{0,1,-1\}^n\) gives
\[
 (a^\T u)(a^\T v)=a^\T G(u,v)a.
\]
A difference of two responses can involve all coordinates even when one
factor in each response has small support. For example, the difference
\(g\odot x-h\odot y\) has this property if \(g,h\) share a small support
and \(x,y\) are arbitrary. Our aim is to measure every such difference
stably with a single choice of the sensors.

Let \(n=2^d\), \(d\ge2\), and \(N=4n\). For \(t=1,\ldots,4\), choose a
uniform bijection \(\rho_t:[n]\to\F_2^d\) and independent uniform signs
\(\epsilon_{tj}\). All choices are independent. Form the blocks
\begin{equation}\label{eq:blocks}
 (F_t)_{\omega j}=\epsilon_{tj}(-1)^{\omega\cdot\rho_t(j)},
 \qquad \omega\in\F_2^d,\quad j\in[n].
\end{equation}
Stack the blocks to form \(F\), with rows \(f_i^\T\) in fixed order.
Independently draw one uniform permutation \(\pi\) of \([N]\).
Use both signs on each directed edge \(i\to\pi(i)\) and put
\begin{equation}\label{eq:read}
 a_i^\pm=\frac{f_i\pm f_{\pi(i)}}2,\qquad
 Q(H)=\frac1{2N}\sum_{i=1}^N\sum_{\sigma\in\{+,-\}}
     \big|(a_i^\sigma)^\T H a_i^\sigma\big|.
\end{equation}
Loops, repeated rows and zero rows count with their multiplicities.

For \(S\subseteq[n]\), write \(\R^S\) for the vectors supported on \(S\).
For a two-dimensional real plane \(U\), define its fiber by
\begin{equation}\label{eq:fiber}
 E_U=\{H\in\Sym_n(\R):H|_{U^\perp\times U^\perp}=0\}.
\end{equation}
Only the plane has a support constraint. In the orthogonal splitting
\(U\oplus U^\perp\), the lower right block of \(H\) vanishes and the
rectangular block is arbitrary. Hence \(\dim E_U=3+2(n-2)=2n-1\).

\begin{theorem}[Uniform stability]\label{thm:main}
Put \(s_n=\max\{2,\lfloor\sqrt d/2\rfloor\}\). There is an absolute
constant \(c>0\) such that, with probability tending to one as
\(d\to\infty\), the inequalities
\begin{equation}\label{eq:main}
             c\fro H\ \le\ Q(H)\ \le\ \fro H
\end{equation}
hold simultaneously for every \(S\subseteq[n]\) of size at most \(s_n\),
every two-plane \(U\subseteq\R^S\), and every \(H\in E_U\).
\end{theorem}

The event in Theorem~\ref{thm:main} permits the choice of \(S,U,H\) after
all the rows and their partners have been revealed. The conclusion applies,
in particular, to the difference of any two responses with one factor
from each in a common \(\R^S\). If the two selected factors span fewer than
two dimensions, extend their span to a two-plane, adding a coordinate if
needed.

Let \(C_{n,s}\) be the infimum of \(Q(H)\) over \(\fro H=1\) in the same
family of fibers with \(|S|\le s\). For an integer \(s\ge2\) put
\[
 a_s=\sup\{a\ge0:\Prob(C_{n,s}\ge a)\longrightarrow1\}.
\]
All limits in \(n\) are along powers of two.
\begin{corollary}\label{cor:uniform}
One has \(\inf_{s\ge2}a_s\ge c>0\).
\end{corollary}
\begin{proof}
For fixed \(s\), eventually \(s_n\ge s\), and \(C_{n,s}\ge C_{n,s_n}\).
Apply Theorem~\ref{thm:main} with its single constant \(c\).
\end{proof}

\subsection{Relation to previous work}

The normalization in \eqref{eq:main} compares a Frobenius norm with a
mean \(\ell_1\) norm. Cai and Zhang \cite{CZ} use this comparison in their
restricted uniform boundedness condition for rank-one projections.
Chen, Chi and Goldsmith \cite{CCG} develop a mixed-norm restricted isometry
for quadratic sampling, with a debiasing step. Kueng, Rauhut and Terstiege
\cite{KRT} prove uniform recovery results for low-rank Hermitian matrices
using independent Gaussian or projective design measurements.
Here the two rows attached to an edge are dependent, and every Walsh row
appears at both ends of the directed permutation. Our estimate is for the
original absolute readings on the union of the fibers in \eqref{eq:fiber}.

Sign measurements alone have elementary ambiguities. For example, every
sign row gives the same quadratic value on all coordinate projectors.
Krahmer and Liu \cite{KL} study the restrictions on signals that permit
recovery under Bernoulli and other subgaussian measurements. Polarization
can instead supply mixed terms. Alexeev, Bandeira, Fickus and Mixon
\cite{ABFM} use such terms along the edges of a graph for phase retrieval.
In \eqref{eq:read} each vertex has just one successor and one predecessor,
and the same permutation supplies both the auxiliary equations and the
final test of the remaining directions.

The trace argument below is related to the use of Hadamard matrices for
asymptotic liberation by Anderson and Farrell \cite{AF}. The limiting
inverse equations have the form of operator-valued additive subordination,
as studied by Belinschi, Mai and Speicher \cite{BMS}. We give a direct
proof for the grouped matrices that occur here. It includes the effect of
conditioning on a growing set of columns and treats the case of equality
in the directional rank condition.

\subsection{Proof strategy}

Writing \(d_i=f_i^\T Hf_i\), polarization controls the sums
\(d_i+d_{\pi(i)}\) and the mixed entries \(f_i^\T Hf_{\pi(i)}\).
There are two obstructions to using diagonal data alone. A large diagonal
could be nearly negated by the permutation. A small diagonal could leave
a subspace of dimension proportional to \(n\) undetected. Section~\ref{sec:bad}
gives examples of the latter obstruction with probabilities bounded away
from zero.

For the small diagonal case we count directions in weak limits of the
two-dimensional row projections. If many projections vanish, we borrow a
direction from a neighbor. Otherwise at most one direction can be deficient.
We supplement that direction using disjoint edges within each Walsh block.
These operations lead to linear equations on single positions and pairs
of positions. Sections~\ref{sec:trace}\textendash{}\ref{sec:root} show that only a small
fraction of the singular values of these equations can be small. A net
on the remaining candidates then costs little enough for a conditional
test with the original edges. For the large diagonal case we count the
possible quantized diagonals by their multiplicities. Section~\ref{sec:finish}
combines the estimates, without choosing a minimum projection length or a
spectral threshold that depends on the support width.

\section{Responses, fibers and arithmetic cost}\label{sec:geometry}

\subsection{Factor equivalence and the fiber representation}

Let \(i_+(H),i_-(H)\) denote the positive and negative inertia indices.
With \(w=(u+v)/2\) and \(z=(u-v)/2\) one has
\(G(u,v)=ww^\T-zz^\T\). Conversely, the spectral theorem realizes every
symmetric matrix with \(i_\pm\le1\) in this form. The difference set consists
exactly of matrices with \(i_\pm\le2\). Indeed, the forward inclusion follows
by writing such a difference as a sum of two positive and two negative
rank-one terms, allowing zero terms. For the reverse inclusion use
\[
 p_1p_1^\T+p_2p_2^\T-q_1q_1^\T-q_2q_2^\T
 =(p_1p_1^\T-q_1q_1^\T)-(q_2q_2^\T-p_2p_2^\T).
\]

The zero response occurs precisely when at least one factor vanishes.
For a nonzero response the polynomial
\((u^\T a)(v^\T a)\) determines its two real linear factors up to exchange
and \((u,v)\mapsto(\lambda u,\lambda^{-1}v)\), \(\lambda\ne0\), by unique
factorization. The factors are collinear at rank one, with their relative
sign determining the sign of the nonzero eigenvalue. At rank two both
inertia indices equal one. A common rescaling of all four factors can
place two real pairs in the unit box while preserving their difference
direction. A discrete input grid imposes a separate restriction, illustrated
in Appendix~\ref{app:examples}.

Choose an orthonormal frame \(V=[g,h]\) for \(U\), and set \(P=VV^\T\).
For \(H\in E_U\) define
\begin{equation}\label{eq:X}
 X=[x,y]=(2I-P)HV,\qquad A=V^\T HV,\qquad B=(I-P)HV .
\end{equation}
Since \(H=PH+HP-PHP\),
\begin{align}
 H&=\tfrac12(VX^\T+XV^\T)=g\odot x+h\odot y,\label{eq:repr}\\
 \fro H^2&=\fro A^2+2\fro B^2,\qquad
 \fro X^2=\fro A^2+4\fro B^2\le2\fro H^2. \label{eq:xbound}
\end{align}
Conversely every \(X\in\R^{n\times2}\) gives a matrix in \(E_U\) by
\eqref{eq:repr}. The kernel consists of \(X=VK\) with \(K^\T=-K\),
or equivalently the line spanned by \([h,-g]\). Thus \eqref{eq:X}
selects a canonical representative. Each \(H\) in this fiber is an
actual response difference \(G(g,x)-G(h,-y)\).

\subsection{The observed sums and differences}

Write \(w_i=V^\T f_i,\ v_i=X^\T f_i,\ d_i=w_i^\T v_i\) and
\(Z_{ij}=|f_i^\T Hf_j|\). We use \(\av\) for the uniform average over
the indicated indices. Since \(F_t^\T F_t=nI\) for every \(t\),
\[
 F^\T F=NI,\qquad
 \frac1{2N}\sum_{i,\pm}a_i^\pm(a_i^\pm)^\T=\frac I2 .
\]
Taking absolute eigenvalues of \(H\) yields \(Q(H)\le\norm{H}_*/2\),
where \(\norm{\cdot}_*\) is the nuclear norm. On matrices of rank at most
four this proves \(Q(H)\le\fro H\).
The sum and difference of the two signed measurements on edge \(i\to j\)
are \((d_i+d_j)/2\) and \(f_i^\T Hf_j\). Hence
\begin{equation}\label{eq:sums}
 \av_i|d_i+d_{\pi(i)}|\le4Q(H),\qquad
 \av_i Z_{i,\pi(i)}\le2Q(H).
\end{equation}
For the remainder of the proof, a \emph{unit matrix} means \(H\in E_U\)
with \(\fro H=1\), represented by \eqref{eq:X}. For such matrices
\begin{equation}\label{eq:l2}
 \av_i\norm{w_i}^2=2,\qquad \av_i\norm{v_i}^2\le2,\qquad
 \av_{i,j} Z_{ij}^2=1 .
\end{equation}
Each identity involving just \(w_i\) or \(v_i\) also holds blockwise.

\subsection{Generating the ternary rows with binary gates}\label{sub:circuit}

The circuit takes \(u,v\) as inputs. A binary addition or subtraction has
unit cost. We allow fan-out, wire permutations and fixed sign conventions
for wires. In particular, a signed sum of two stored wires can always be
formed up to a known overall sign by a single sum or difference. The same
convention on both factors cancels when they are multiplied.

\begin{proposition}\label{prop:gates}
Pad an input of length \(m\) with zeros to the next power of two \(n\)
(including \(n=m\)). The construction uses \(8n\) products and no output
arithmetic to form the \(8n\) labels in \eqref{eq:read} for \(G(u,v)\).
The number of input additions and subtractions is
\begin{equation}\label{eq:cost}
  2\left(m+4(n-1)\log_2 n+\sum_{t=1}^4(k_t-1)_+
           +|\cC|+8n\right).
\end{equation}
Here \(k_t\) is the smaller count of the two column signs among the
\(m\) real inputs, and \(\cC\) takes every other vertex on each cycle of
\(\pi\), using \(\lceil j/2\rceil\) vertices on a cycle of length \(j\).
\end{proposition}
\begin{proof}
An overall sign change of a block permutes the two labels on some edges
and can change the signs of entire linear forms. Apply it if needed so
that the block has \(k_t\) negative column signs. On one input \(x\)
compute the zero wire and \(S_x=\sum_j x_j\) in \(m\) gates in total.
For every row let \(D_i\) be the sum of inputs with negative row signs.
On \(\cC\) also form \(P_i=S_x-D_i\). On an edge \(i\to j\) the half
difference is \(D_j-D_i\), and the half sum is \(P_i-D_j=P_j-D_i\).
The cover supplies at least one of \(P_i,P_j\). We charge both gates
even on a loop.

To compute all \(D_i\) in a block, first form the sum \(D_0\) over
negative column signs in \((k_t-1)_+\) gates. In column-label order let
\(y_{\rho_t(j)}=\epsilon_{tj}x_j\), using the adjusted signs. For a
frequency \(\omega\),
\[
 D_\omega=D_0+\sum_{\omega\cdot a=1}y_a .
\]
Split the vector into halves \(y_0,y_1\) according to a binary digit,
and write \(W_h\) for the ordinary unnormalized Walsh matrix of size
\(h=n/2\). The outputs with frequency digit zero are obtained recursively
from \(y_0+y_1\), with the same base \(D_0\). The coordinate of this sum
with remaining label zero is never needed. To get the outputs with
frequency digit one, add \(W_hy_1\) to the first half of the outputs.
Indeed, changing that digit changes the indicator for the last half
by the character of the other digits. The additional cost after \(D_0\)
therefore satisfies
\[
 L(1)=0,\qquad L(2h)=L(h)+(h-1)+h\log_2 h+h,
 \qquad L(n)=(n-1)\log_2 n .
\]
This accounts for all input wires on one side. Doubling gives
\eqref{eq:cost}. Restoring the label order is a fixed permutation.
\end{proof}

The cost concerns generation with a known choice of rows and units.
There are no fitted calibration parameters in this model. Decoding,
estimating unknown hardware gains and forming a full response matrix are
separate tasks.

\section{Failures of diagonal tests}\label{sec:bad}

Consider the linear map \(H\mapsto(d_i)_{i=1}^N\) on \(E_U\).
The measurement model does not supply the full diagonal separately.
A loop may reveal an individual diagonal entry. The examples below
explain the need to retain the mixed terms in \eqref{eq:sums}.

\begin{example}[Two coordinate pairs]\label{ex:pairs}
Take \(g=(e_1+e_2)/\sqrt2\), \(h=(e_3+e_4)/\sqrt2\).
In each block the two label differences are distinct except with
probability \(1/(n-3)\). When distinct, the two corresponding Walsh
characters are independent under the uniform row measure. Both projections
vanish on a quarter of the rows. With probability at least \(1-4/(n-3)\)
any two blocks thus give at most \(3n/2\) nonzero equations, leaving
nullity at least \(n/2-1\) on the fiber.
\end{example}

Call a four-element set \(T\subset[n]\) \emph{balanced} if in each of
the four blocks its column labels sum to zero in \(\F_2^d\) and the
product of its column signs is positive. Put
\(g_T=\frac12\sum_{j\in T}e_j\).
In each block the four labels form an affine plane. After dividing
the four entries by the first, their values have the form
\(1,a,b,ab\) for independent uniform signs \(a,b\) under the row measure.
Thus \(|f_i^\T g_T|\) equals two on a quarter of the rows and zero elsewhere.

\begin{proposition}[Four and eight balanced coordinates]\label{prop:bad}
With probability at least \(1/385-o(1)\) there is a balanced \(T\).
For every \(j\notin T\), the frame \(V=[g_T,e_j]\) then has
\begin{equation}\label{eq:five}
 \av_{i\text{ in block }t}\frac{w_iw_i^\T}{\norm{w_i}^2}
     =\diag(1/5,4/5),\qquad t=1,\ldots,4 .
\end{equation}
The diagonal map has nullity at least three on this fiber.
With probability at least \(1/296449-o(1)\) there are two disjoint
balanced sets \(T,T'\) for which the diagonal map on the fiber associated
with the plane spanned by \(g_T,g_{T'}\) has nullity at least \(n/4-1\).
\end{proposition}
\begin{proof}
For the first frame the diagonal entries in \eqref{eq:five} follow from
the two possible amplitudes. On rows with nonzero first component the
denominator is five, so the mixed entry vanishes by column orthogonality.
If \(x\) is supported on \(T\) with \(\sum_jx_j=0\), then \(g_T\odot x\)
has zero diagonal data. Indeed, whenever \(f_i^\T g_T\ne0\), the four
signs agree. These matrices form a three-dimensional space.

Suppose that the two label difference spaces of \(T,T'\) intersect
trivially in every block. Four independent characters then give the two
nonzero events independently. The active fraction is
\(1-(3/4)^2=7/16\). Hence at most \(7n/4\) of the \(4n\) diagonal equations
can contribute to the rank on a space of dimension \(2n-1\).

Let \(B_4\) count balanced sets and \((b)_j=b(b-1)\cdots(b-j+1)\).
We claim that \(\E(B_4)_j\to\mu^j\) for \(1\le j\le4\), where
\(\mu=1/384\). In an ordered tuple of distinct four-sets, let \(v\)
be the size of the union and \(r\) the binary rank of the incidence rows.
In each block the \(r\) pivot labels are determined by the remaining
labels. The probability is \(O(n^{-r})\) in that block. The union of
a row basis contains every coordinate, so \(v\le4r\). Equality forces
the basis supports to be disjoint, in which case no further distinct
weight-four row can lie in their span. Thus the total contribution of
overlapping tuples is \(O(n^{-1})\), by summing over the finitely many
incidence patterns.

For disjoint tuples there are \((n)_{4j}/24^j\) choices. In each successive
set the first three labels in a block determine the fourth. The required
label is distinct from those three and collides with an earlier label
with probability \(O(1/n)\). The sign constraint costs another factor
\(1/2\). The joint probability across all blocks is consequently
\((2n)^{-4j}(1+O(n^{-1}))\), proving the claim. A nontrivial intersection
of the two difference spaces in a block requires a further independent
relation equating a two-label sum from each set. This contributes
\(O(n^{-1})\) to the expected count of disjoint bad pairs.

By Cauchy\textendash{}Schwarz, \(\Prob(B_4>0)\ge(\E B_4)^2/\E B_4^2\).
The ratio tends to \(\mu/(1+\mu)=1/385\). For \(Y=(B_4)_2\), use
\(Y^2=(B_4)_4+4(B_4)_3+2(B_4)_2\).
Subtracting the probability of a bad pair gives a lower bound of
\[
 \frac{\mu^4}{\mu^4+4\mu^3+2\mu^2}-o(1)
    =\frac1{296449}-o(1).
\]
\end{proof}

The sum of the four least eigenvalues in \eqref{eq:five} is \(4/5\).
In particular, imposing a threshold of one on that sum would discard
planes with probability bounded away from zero. The examples concern
diagonal equations. Appendix~\ref{app:examples} verifies positive lower
bounds for the actual measurements on specific fibers of both types.

\section{Uniform events and projected directions}\label{sec:counts}

\subsection{Concentration and a finite list}

We use a bounded differences estimate throughout. Suppose that a function
of independent permutations and independent bits changes by at most \(b_j\)
when two available images are interchanged at exposure step \(j\), or when
the bit at that step is flipped. The conditional range length of the
corresponding Doob increment is at most \(b_j\). For a permutation, the
interchange pairs all completions of the two choices. The log moment
generating function of a centered increment has second derivative equal
to its variance under exponential tilting, bounded by \(b_j^2/4\).
Iteration and optimization give the one-sided deviation bound
\begin{equation}\label{eq:bd}
 \exp\left(-2u^2\Big/\sum_j b_j^2\right)
\end{equation}
at distance \(u>0\). We use the same estimate for adapted variables in
\([0,1]\) whose conditional means have a common lower or upper bound,
by subtracting the conditional means.

We shall also need a uniform linear estimate.
\begin{lemma}[Linear spread]\label{lem:spread}
For an absolute \(\alpha_0\in(0,1]\), with probability tending to one,
\begin{equation}\label{eq:spread}
      \av_i |f_i^\T x|\ge\alpha_0\norm{x}
                    \qquad(x\in\R^n).
\end{equation}
\end{lemma}
Appendix~\ref{app:linear} proves the estimate with two independent
complete blocks. Averaging over all four costs at most a factor of two.

Write \(s=s_n\). Embed an ordered list of \(s\) distinct coordinates
in \([n]\). On the orthonormal two-frames in \(\R^s\) take an internal
\(1/n\)-net in Frobenius norm. This covers smaller supports by padding.
For each such choice list every binary classification of the sign patterns
on those \(s\) coordinates, including the constant classifications.
The number of entries in the resulting list is at most
\begin{equation}\label{eq:list}
 \cN_n=n^s(1+2\sqrt2\,n)^{2s}\,2^{\,2^s},
 \qquad \log\cN_n=n^{o(1)}.
\end{equation}
Indeed, a subset of a Euclidean ball of radius \(B\) in dimension \(m\)
has an internal \(r\)-net of size at most \((1+2B/r)^m\), by packing.
Within a block, every pattern that occurs has the same multiplicity,
since the patterns are the signed image of a binary linear map.
Each nonempty pattern class therefore has global frequency at least
\(\rho_n=2^{-s}/4=n^{-o(1)}\).
We use the list only in probability bounds. We can choose an entry
after the data have been observed once a bound holds simultaneously
for all entries.

\subsection{A weighted choice of independent characters}

For a set of coordinates \(J\), let \(r_t(J)\) be the rank over
\(\F_2\) of the columns \((1,\rho_t(j))^\T\), \(j\in J\), in block \(t\).
\begin{lemma}\label{lem:weighted}
Except on an event of probability at most \(n^{-3/4+o(1)}\),
\begin{equation}\label{eq:rank}
           \sum_t r_t(J)\ge3|J| \qquad (|J|\le s).
\end{equation}
Whenever \eqref{eq:rank} holds, for any nonnegative weights \((b_j)_{j\in S}\) of sum one,
\(|S|\le s\), there are independent subsets \(I_t\) of the augmented
columns in their respective blocks such that
\(\sum_t q_t\ge3\), where \(q_t=\sum_{j\in I_t}b_j\).
\end{lemma}
\begin{proof}
Fix \(k\) coordinates and reveal their labels one at a time within each
block. The conditional probability that a new augmented column belongs
to the preceding span is at most \(2^k/(n-k)\). Failure of \eqref{eq:rank}
requires at least \(k+1\) such events among \(4k\) exposures. A union bound
over the positions of these events and the support gives
\[
 \sum_{k=1}^s\binom nk\binom{4k}{k+1}
       \left(\frac{2^k}{n-k}\right)^{k+1}
 \le n^{-1}2^{s^2+O(s+\log s)}=n^{-3/4+o(1)} .
\]
Here \((n/(n-k))^{k+1}=1+o(1)\) uniformly, and \(s^2\le d/4\) for
large \(d\).

Scan \(S\) in nonincreasing order of weight. Retain a column in each
block precisely when it increases the rank of that block. For each prefix
\(J_k\) the retained columns form a basis of its span. Writing \(b_{(k)}\)
for the ordered weights and appending a zero, we get
\[
 \sum_t q_t
 =\sum_{k=1}^{|S|}(b_{(k)}-b_{(k+1)})\sum_t r_t(J_k)
 \ge3\sum_{k=1}^{|S|} k(b_{(k)}-b_{(k+1)})=3 .
\]
\end{proof}

Under the uniform row measure in a block, multiply the entire row by an
extra independent uniform sign. This augments the input of the binary
linear map by one uniform bit. The signs on \(I_t\) are then independent
and uniform, even when the constant character is among the columns.
Common sign reversal preserves all the norms and inner products below.
The remaining columns need only be orthogonal to the retained ones.

\subsection{Counting after taking weak limits}

Consider any sequence satisfying \eqref{eq:rank}, with any allowed frames,
and take a subsequence along which the empirical distributions of \(w_i\)
in the four blocks converge weakly to \(\mu_t\). Tightness follows from
\eqref{eq:l2}. For unit \(e\in\R^2\) put
\[
 \alpha_t=\mu_t\{w\ne0\},\quad p_t(e)=\mu_t\{e^\T w\ne0\},\quad
 \alpha=\rbar{\alpha_t},\quad p(e)=\rbar{p_t(e)} ,
\]
where a bar denotes the mean over the four blocks.
\begin{lemma}[Directional counts]\label{lem:directions}
Every such limit satisfies
\begin{align}
 \alpha&\ge\tfrac14,\qquad
 p(e)\ge (7-\sqrt{22})/12>3/16,\label{eq:direction}\\
 \rbar{p_t(e)+\tfrac25p_t(e)(1-p_t(e))}&\ge\tfrac14
                             \qquad(\norm e=1).\label{eq:compensate}
\end{align}
If \(\alpha\ge1/2\), at most one unoriented direction has \(p(e)<1/4\).
\end{lemma}
\begin{proof}
In the scalar case take \(c_j=e^\T(g_j,h_j)^\T\). In the vector case
take \(c_j=(g_j,h_j)^\T/\sqrt2\). In both cases \(\sum_j\norm{c_j}^2=1\).
Use Lemma~\ref{lem:weighted} with \(b_j=\norm{c_j}^2\).
For a uniform row of one block put
\[
 Y=\sum_{j\in S}c_j f_{ij},\qquad R=\sum_{j\in I_t}c_j f_{ij},\qquad
 K=\sum_{j\in I_t}c_jc_j^\T,\qquad q=\tr K.
\]
Then \(\E\norm Y^2=1\) and \(\E\ip YR=\E\norm R^2=q\).
Independence after common sign reversal gives
\[
 \var(\norm R^2)=4\!\!\sum_{\substack{j<k\\j,k\in I_t}}\ip{c_j}{c_k}^2
      =2\tr(K^2)-2\sum_{j\in I_t}\norm{c_j}^4.
\]
This is at most \(V_0(q)=2q^2\) in the scalar case and \(V_0(q)=q\)
in the vector case, since \(K\preceq I_2/2\) in the latter.

For \(A_\tau=\{\norm Y>\tau\}\), write \(p_\tau=\Prob(A_\tau)\).
Cauchy\textendash{}Schwarz on \(A_\tau\) and the direct bound on its complement
give \(q\le\tau\sqrt q+(\E\ind_{A_\tau}\norm R^2)^{1/2}\).
Bounding the covariance of \(\ind_{A_\tau}\) and \(\norm R^2\) yields
\begin{equation}\label{eq:truncated}
 (q-\tau\sqrt q)_+^2
 \le q p_\tau+\sqrt{V_0(q)p_\tau(1-p_\tau)} .
\end{equation}
Pass to a further subsequence on which the four retained weights converge,
still denoting their limits by \(q_t\), so \(\sum_t q_t\ge3\).
First let \(n\to\infty\) at common continuity thresholds, then
\(\tau\downarrow0\). This gives
\begin{equation}\label{eq:limits}
 q_t^2\le q_t p+\sqrt{V_0(q_t)p(1-p)},\qquad
 p=p_t(e)\ \text{or}\ \alpha_t .
\end{equation}
The second moments need not pass to the limit. Each direction may use
its own further subsequence, since the four \(\mu_t\) remain unchanged.

In the vector case \(q_t(q_t-p)_+^2\le p(1-p)\). For \(x=(7+20p)/16\),
\[
 x(x-p)^2-p(1-p)=\frac{(4p-1)^2(20p+343)}{4096}\ge0 .
\]
Since \(x>p\) and \(y(y-p)^2\) increases for \(y>p\), this gives
\(q_t\le7/16+5\alpha_t/4\). Averaging proves the first bound.

In the scalar case \(q_t\le g_0(p_t(e))\), where
\(g_0(p)=p+\sqrt{2p(1-p)}\). By concavity, \(g_0(p(e))\ge3/4\),
which gives the lower bound on \(p(e)\). For \(0\le p\le1\),
\[
 p+\tfrac25p(1-p)\ge\tfrac35g_0(p)-\tfrac15.
\]
Indeed, it suffices to show \(1+4p-2p^2\ge3\sqrt{2p(1-p)}\).
The left side is positive and the difference of the squares is
\[
 F_0(p)=1-10p+30p^2-16p^3+4p^4
       =(1-5p)^2+p^2(5-16p+4p^2).
\]
On \([0,1/4]\) the last expression is positive. On the remaining interval
use \(F_0'(1/4)>0\) and \(F_0''(p)=12+48(p-1)^2>0\).
Averaging yields \eqref{eq:compensate} because
\((3/5)(3/4)-1/5=1/4\).
Finally \(p(e)+p(e')\ge\alpha\) whenever \(e,e'\) are noncollinear.
\end{proof}

\section{Equations on single positions and pairs}\label{sec:records}

\subsection{Auxiliary linear maps}

Put \(h_i=1+\norm{w_i}\) and introduce the normalized diagonal average
\begin{equation}\label{eq:diagonal}
                  D(H)=\av_i |d_i|/h_i .
\end{equation}
The normalization gives \(|d_i|/h_i\le\norm{v_i}\), even if the projected
lengths vary widely. Section~\ref{sec:large} will show that a sequence of
small actual readings must have small \(D(H)\) on suitable high probability
events. In this section we construct two auxiliary linear maps \(T\) on
\(X\in\R^{n\times2}\). In each case the vector of equations is \(\sqrt n\,TX\).
We keep the two entries at each coordinate adjacent when viewing \(X\)
as a vector. Every equation acts on one or two of the vectors \(v_i\).

Use two independent families of auxiliary bits, independent of \(F,\pi\).
Within each family the bits are independent across all vertices. The
same two families can be used for every list entry. They play no part in
generating the measurements.

\begin{definition}[Borrowing a direction]\label{def:borrow}
The current binary classification splits the positions into \(\cA,\cZ\).
For \(i\in\cA\) use \(d_i/h_i\). For \(i\in\cZ\) use a bit \(\eta_i\)
of success probability \(7/8\). On success take \(j=\pi(i)\) if
\(\pi(i)\in\cA\), and otherwise take \(j=\pi^{-1}(i)\) if it belongs
to \(\cA\). Record \(w_j^\T v_i/h_j\) when a neighbor is chosen, and
zero in every other case. Set \(\varepsilon=\max_{i\in\cZ}\norm{w_i}\),
using zero for the empty maximum. Every group has one position.
\end{definition}

\begin{definition}[Matching within blocks]\label{def:match}
Label each position zero or one by the current classification. Scan sources
in order \(i=1,\ldots,N\). Select \(i\to j=\pi(i)\) if the two positions
lie in the same Walsh block, their labels differ, neither is occupied
by a previously selected edge, and an auxiliary bit \(\theta_i\) of
success probability \(\theta=15/16\) succeeds. Mark both endpoints occupied.
Let \(\cM\) be this directed matching. Record \(d_i/h_i\) at every vertex.
For each selected pair record, in addition,
\[
             (w_j^\T v_i+w_i^\T v_j)/(h_i h_j).
\]
The endpoints of each selected edge form a group of size two, in source
and target order. All other groups have size one. Set \(\varepsilon=0\).
\end{definition}

Each definition gives at most \(6n\) equations. The additional pair
equation is the difference of the two actual readings multiplied by
\(2/(h_i h_j)\). Individual \(d_i\)'s enter only as necessary conditions
on candidates. In either construction,
\begin{equation}\label{eq:smallT}
        \frac{\norm{TX}_1}{\sqrt n}
        \le4\left[D(H)+4Q(H)+2\sqrt2\,\varepsilon\right].
\end{equation}
Indeed \(2f_i^\T H f_j=w_j^\T v_i+w_i^\T v_j\), so a borrowed equation
has absolute value at most \(2Z_{ij}+\varepsilon\norm{v_j}\).
An edge is borrowed at most once since exactly one endpoint is in
\(\cZ\). A vertex lends to at most two positions. Sum these bounds and
use \eqref{eq:sums}\textendash{}\eqref{eq:l2} and \(N/n=4\). The pair construction
uses disjoint edges and has no error term.

For a group of size \(k\), write \(L\) for its local matrix on
\(\R^k\otimes\R^2\), and \(M=L^\T L\). A single-position row has norm
at most one. In a pair the two diagonal rows act on different positions,
and the extra row has squared norm
\((\norm{w_i}^2+\norm{w_j}^2)/(h_i h_j)^2\le1\). Thus
\(0\preceq M\preceq2I\). Write
\begin{equation}\label{eq:localranks}
 r(M)=\rank M,\qquad
 r_e(M)=\rank\big[(I_k\otimes e)^\T M(I_k\otimes e)\big]
       =\rank\big[L(I_k\otimes e)\big] .
\end{equation}
The second rank counts constraints when each position is restricted to
the line through \(e\). In each block give a group mass \(k/n\), obtaining
a probability law \(\nu_{t,n}\) of \((k,M)\) on a disjoint union of two
compact sets. The spectral argument requires subsequential limits \(\nu_t\) to satisfy
\begin{equation}\label{eq:ranks}
 \sum_t\int\frac{r(M)}k\dd\nu_t\ge2,\qquad
 \sum_t\int\frac{r_e(M)}k\dd\nu_t\ge1 \quad(\norm e=1).
\end{equation}
We count ranks directly on the limiting groups. Positive eigenvalues may disappear
in a weak limit.

\subsection{Borrowing when fewer than half the projections survive}\label{sub:borrow}

Suppose first that the limiting fraction \(\alpha\) of nonzero projections
is below \(1/2\). Write \(z=1-\alpha\). Take \(\varepsilon_n\downarrow0\)
sufficiently slowly that the empirical law in every block of
\((w_i,\ind_{\{\norm{w_i}>\varepsilon_n\}})\) converges to the law of
\((w,\ind_{\{w\ne0\}})\) under \(\mu_t\).
To do this, choose decreasing common continuity thresholds converging
to zero. For each threshold wait until the four joint laws are sufficiently
close to their limits in a metric for weak convergence, with tolerances
tending to zero. Bounded convergence gives the limiting labels.
Take \(\cA=\{i:\norm{w_i}>\varepsilon_n\}\) in
Definition~\ref{def:borrow}. This is among the classifications
in \eqref{eq:list}. We next prove estimates simultaneously for all entries,
before selecting this one.

Within \(\cA\) let \(A_l\) range over nonempty sign patterns on the
selected coordinates. Let \(Z_k\) consist of the positions in \(\cZ\)
borrowing from pattern \(A_k\), and let \(Z_0\) contain the positions
that do not borrow. Write \(a_l=|A_l|/N,\ z_n=|\cZ|/N\). Denote by
\(e(C,D)\) the number of nonloop edges from class \(C\) to class \(D\).

\begin{lemma}\label{lem:relative}
With probability tending to one, simultaneously for all list entries,
\begin{align}
 \frac{|Z_k|}N&=\frac78 z_n a_k\left(1+\frac{Nz_n-1}{N-1}\right)
              +O(N^{-1/4})\qquad(k\ne0),\label{eq:borrowmass}\\
 |Z_k|&\le3Nz_na_k,\quad e(A_l,Z_k)\ge Na_lz_na_k/2\qquad(k\ne0),\notag\\
 e(A_l,A_k)&\ge Na_la_k/2,\qquad e(A_l,Z_0)\ge Na_lz_n/16 .
 \label{eq:edges}
\end{align}
The estimates involving \(\cZ\) are understood trivially if it is empty.
\end{lemma}

\begin{proof}
Condition on the selected columns and classification. For a position in
\(\cZ\), an outgoing neighbor in \(A_k\) has probability \(a_k\).
An outgoing neighbor in \(\cZ\) distinct from the position itself leaves
\(N-1\) possible predecessors, of which \(Na_k\) are in \(A_k\).
Multiplication by the bit probability gives the main term of
\eqref{eq:borrowmass}. The expected value of \(e(A_l,A_k)\) is
\(Na_la_k-\ind_{\{l=k\}}a_l\). Edges from \(A_l\) to positions in
\(\cZ\) with bit zero contribute expectation \(Na_lz_n/8\) to the
last count. Paths \(A_l\to\cZ\to A_k\) with a successful middle bit
contribute expectation
\[
         (7/8)Na_l z_n\,\frac{Na_k}{N-1}
\]
to \(e(A_l,Z_k)\). This counts two-cycles as well.

A transposition of images or a change of one bit changes each of these
counts by a bounded amount. Apply \eqref{eq:bd} with deviation \(N^{3/4}\)
and take a union bound using \eqref{eq:list} and the at most \(2^{2s}\)
pairs of patterns per entry. The main terms dominate the errors uniformly,
since \(N^{-1/4}=o(\rho_n^3)\) and \(a_l,z_n\) when positive are at least
\(\rho_n\). This proves the asserted bounds.
\end{proof}

The sum of the absolute errors in \eqref{eq:borrowmass} is
\(O(2^s N^{-1/4})=o(1)\). Each borrowed coefficient equals that of its
lending pattern. Averaging over all blocks, the limiting law of the
nonzero coefficients is therefore the nonzero part of the projected
law, multiplied by \(1+(7/8)z(1+z)\) and mapped by
\(w\mapsto w/(1+\norm w)\). The remaining mass is placed at zero.
The map is continuous and preserves the nonzero directions. Consequently
the limiting ranks per position, averaged over the four blocks, satisfy
\begin{align}
 \alpha[1+(7/8)z(1+z)]&=1-z/8-7z^3/8\ge275/512>1/2,\notag\\
 p(e)[1+(7/8)z(1+z)]&\ge(3/16)(53/32)=159/512>1/4 .
 \label{eq:borrowranks}
\end{align}
Here \(1/2<z\le3/4\) by Lemma~\ref{lem:directions}.
This verifies \eqref{eq:ranks} for every convergent subsequence of the
group laws in this case.

\subsection{The conditional law after borrowing}\label{sub:orbit}

Fix \(F\) and a list entry. Given \((\pi,\eta)\), permute within each
\(A_l,Z_k,Z_0\) separately and let \(\sigma\) be the resulting permutation.
Act on the pair by
\[
      (\pi,\eta)\longmapsto
      (\sigma\pi\sigma^{-1},\,\eta\circ\sigma^{-1}).
\]
The classes remain the same sets. In particular each borrowing position
still uses its original lending pattern. Although the vectors \(w_i\)
within a \(Z_k\) need not agree, the local borrowed equation at each
position does not change. Thus \(T\), the classes and the edge counts are
constant on the orbit. The acting group is unchanged along each orbit,
so these orbits partition the sample space. All samples on one orbit
have the same probability. Independent uniform permutations within the
classes applied to a representative give the conditional law on the orbit.

For \(i\in C=A_l\) and \(j\in D\), \(j\ne i\), the estimates above give
\begin{equation}\label{eq:orbit}
 \Prob\{\pi(i)=j\mid F,\text{orbit}\}
 =\frac{e(C,D)}{|C|(|D|-\ind_{\{C=D\}})}
 \ge\frac1{16N}.
\end{equation}
For \(D=Z_k\) use its upper bound in Lemma~\ref{lem:relative}, and for
\(D=Z_0\) use \(|Z_0|\le Nz_n\). The estimate is uniform even for rare
patterns.

\begin{lemma}[Conditional test after borrowing]\label{lem:borrowtest}
Assume \eqref{eq:spread}, the bounds in \eqref{eq:edges} for the current list entry,
and \(\varepsilon\le\alpha_0^2/(16\sqrt2)\). There are absolute
\(b_1,\chi_1>0\) such that, for every unit matrix fixed given \(F\)
and the orbit, and all sufficiently large \(N\),
\[
 \Prob\{\av_i Z_{i,\pi(i)}<b_1\mid F,\text{orbit}\}
                              \le e^{-\chi_1 N}.
\]
\end{lemma}
\begin{proof}
Applying \eqref{eq:spread} twice and the Euclidean triangle inequality gives
\[
 \av_{i,j}Z_{ij}\ge \alpha_0\av_j\norm{Hf_j}
  \ge\alpha_0\left(\sum_a(\av_j|(Hf_j)_a|)^2\right)^{1/2}
  \ge\alpha_0^2.
\]
Set \(K=4/\alpha_0^2\), \(Z'_{ij}=\min(Z_{ij},K)\).
The loss in the average is at most \(1/K\) by \eqref{eq:l2}. Discard
loops at further cost at most \(K/N\). When both endpoints are in \(\cZ\),
\(Z_{ij}\le\varepsilon(\norm{v_i}+\norm{v_j})/2\), so discarding these
terms costs at most \(\sqrt2\,\varepsilon\). By symmetry,
\[
             N^{-2}\sum_{i\in\cA,\,j\ne i}Z'_{ij}\ge\alpha_0^2/4
\]
for large \(N\). Hence \eqref{eq:orbit} bounds the conditional expectation
of \(\av_i Z'_{i,\pi(i)}\) from below by \(\alpha_0^2/64\).
A within-class transposition changes at most four edges. Apply
\eqref{eq:bd} with \(b_1=\alpha_0^2/128\) and
\(\chi_1=b_1^2/(8K^2)\).
\end{proof}

\section{A matching for one deficient direction}\label{sec:match}

\subsection{Counting the extra constraints}

Suppose now that \(\alpha\ge1/2\). If every \(p(e)\ge1/4\), use the
constant label in Definition~\ref{def:match}. The matching is empty, and
the diagonal equations already give \eqref{eq:ranks} on the limiting
groups. Otherwise let \(e_*\) represent the unique deficient direction
from Lemma~\ref{lem:directions}. As in Section~\ref{sub:borrow}, take
a slowly decreasing threshold and label positions by
\(\ind_{\{|w_i^\T e_*|>\varepsilon_n\}}\), so that their joint laws with
\(w_i\) converge in each block to the actual nonzero indicator of that
component and its vector. Write \(p_{t,n}\to p_t=p_t(e_*)\) for the
label-one frequencies. The classification again belongs to \eqref{eq:list}.

In block \(t\) let \(C_t\) count edges with both endpoints in the block,
opposite labels and a successful bit. Let \(J_t\) count vertices with
both an incoming and an outgoing edge of this kind. If \(m_t\) is the
number of selected edges, then \(m_t\ge C_t-J_t\).
Every rejected candidate has an endpoint shared with a previously
selected edge. Assign it to one such endpoint. At that vertex the only
two incident edges are the selected one and the rejected one, so no
two rejected edges receive the same assignment.

Conditioning on the labels, set \(p=p_{t,n}\). Direct counting gives
\begin{equation}\label{eq:candidates}
 \frac{\E C_t}n=\frac{2\theta n}N p(1-p),\qquad
 \frac{\E J_t}n=\frac{\theta^2 n^2}{N(N-1)}p(1-p).
\end{equation}
For the second identity, if a vertex has \(b\) eligible opposite-label
neighbors, the probability that its successor and predecessor both
belong to that set is \(b^2/[N(N-1)]\). The two source bits are independent,
including on a two-cycle.
The counts \(C_t,J_t\) have bounded changes under transpositions and
bit flips. By \eqref{eq:bd} and \eqref{eq:list}, with probability tending
to one the two normalized counts differ from their means by \(O(n^{-1/4})\)
simultaneously for all entries. We need no concentration of the greedy
matching itself. Along a sequence satisfying these estimates,
\begin{equation}\label{eq:compmatch}
 \liminf\frac{m_t}n
 \ge\left(\frac{\theta}2-\frac{\theta^2}{16}\right)p_t(1-p_t)
 =\frac{1695}{4096}p_t(1-p_t)\ge\frac25p_t(1-p_t).
\end{equation}

Include the vectors and labels of all positions in the group laws
temporarily. These laws are tight because sampling a group with mass
\(k/n\) and then a uniform position in it gives the original row marginal,
and \(k\le2\). Pass to a convergent subsequence, with \(m_t/n\to\bar m_t\).
Almost every limiting pair has one endpoint with nonzero \(e_*\)
component and the other with zero component. On the restricted input
line, the first endpoint supplies an independent diagonal equation and
the mixed row supplies an equation on the other position. The gain is
one per pair. Since pairs have mass \(2\bar m_t\) and their ranks are
divided by two, the average restricted rank over the four blocks is
\[
  \tfrac14\sum_t(p_t+\bar m_t)
   \ge \tfrac14\sum_t\big(p_t+\tfrac25p_t(1-p_t)\big)\ge\tfrac14 .
\]
The last step is \eqref{eq:compensate}. For other directions the existing
diagonal ranks suffice, and the total rank per position is at least
\(\alpha\ge1/2\) on average. The local matrices depend continuously on
the vectors for each fixed group type. Passing to \((k,M)\) thus gives
\eqref{eq:ranks} with both inequalities valid also at equality.

\subsection{Conditioning on the directed matching}\label{sub:weighted}

Fix \(F\), the current list entry and \(\cM\). Let \(R\) be the unused
sources and \(C\) the unused targets, and put \(U_0=R\cap C\).
No vertex of \(\cM\) is both a source and a target, hence \(R\cup C=[N]\).
The map \(T\) is now fixed.

\begin{lemma}[Remaining permutation]\label{lem:weights}
For \(i\in R,j\in C\) put \(b_{ij}=1/16\) if, immediately before scanning
\(i\), the two vertices are unoccupied by the earlier edges of \(\cM\),
in the same block and oppositely labeled. Put \(b_{ij}=1\) otherwise.
For a bijection \(\sigma:R\to C\),
\begin{equation}\label{eq:weights}
  \Prob\{\pi|_R=\sigma\mid F,\cM\}
           \ \propto\ \prod_{i\in R} b_{i,\sigma(i)}.
\end{equation}
\end{lemma}
\begin{proof}
The occupied set before scanning \(i\) is determined by the edges of
\(\cM\) with source less than \(i\). Each selected source must have a
successful bit, contributing a common factor \(\theta^{|\cM|}\).
At each remaining source an eligible edge must have a failed bit.
All other bits are unrestricted. Induction in scan order proves these
conditions are sufficient as well. The uniform prior on permutations and
independence of the integrated bits give \eqref{eq:weights}.
\end{proof}

\begin{example}[A nonuniform conditional law]\label{ex:conditional}
Take \(n=4\), natural column order and positive signs in each block.
Use the nonzero indicator of the sum of the first two columns as label.
Index the 16 positions from zero, so labels alternate. Condition on
\(\cM=\{12\to13\}\), on the last two positions in each block being loops,
and on \(13\to12\). In the first three blocks also fix the unordered
target set of the first two positions to those same two positions.
For each such pair the identity has weight one and the interchange
has weight \(1/256\), since both bits must then fail.
The probability of a swap is exactly \(1/257\), and that of all three
swaps is \(1/257^3=1/16974593\). Thus even these four complete blocks
do not have a uniform residual law.
\end{example}

\subsection{Spread on unused vertices}

Let \(\cJ\) contain the vertices whose successor and predecessor are
both outside their own block. Necessarily \(\cJ\subset U_0\) for every
classification. For any vertex the probability of this event is
\((3n)^2/[N(N-1)]\). Given \(F\) satisfying \eqref{eq:spread}, for unit
\(e\) one has \(\av_i|w_i^\T e|\ge\alpha_0\). Also
\(\norm{w_i}\le\sqrt s\) by the support constraint.
Changing two images changes at most four memberships of \(\cJ\).
By \eqref{eq:bd}, the failure probability for a fixed constant downward
deviation of \(N^{-1}\sum_{i\in\cJ}|w_i^\T e|\) is \(O(\exp(-c_0N/s))\)
for some \(c_0>0\). Use a fixed \(\alpha_0/16\)-net of the unit circle,
a union bound over \eqref{eq:list}, and
\(\av_i |w_i^\T(e-e')|\le\norm{e-e'}\).
Taking the downward deviation \(\alpha_0/8\) proves, with probability
tending to one, the simultaneous estimate
\begin{equation}\label{eq:unused}
 \frac1N\sum_{i\in U_0}|w_i^\T e|\ge h_0\norm e,\qquad
 h_0=\alpha_0/4,\qquad e\in\R^2 .
\end{equation}
For the subsequent conditional test we retain only \eqref{eq:unused},
which is determined by \(F,\cM\). Revealing \(\cJ\) or the candidate
counts would give extra information about the remaining permutation.

For a unit matrix put \(W=N^{-1}\sum_{j\in U_0}\norm{Hf_j}\). Projecting
onto \(U^\perp\) gives \(Bw_j\), and the component in \(U\) has frame
coordinates \(Aw_j+B^\T f_j\), using \eqref{eq:X}. Apply
\eqref{eq:unused} row by row and the triangle inequality in Euclidean
space. Also \(N^{-1}\sum_{j\in U_0}\norm{B^\T f_j}\le\fro B\) by
Cauchy\textendash{}Schwarz and \(F^\T F=NI\). It follows that
\[
 W\ge h_0\fro B,\qquad W\ge h_0\fro A-\fro B,\qquad
 W\ge\frac{h_0^2}{1+(1+\sqrt2)h_0}\ge h_0^2/4 .
\]
The third inequality uses \(1\le\fro A+\sqrt2\fro B\). This transfers
the two-dimensional estimate to every matrix in the full fiber.

\subsection{A conditional test by exchanging pairs}\label{sub:exchange}

\begin{lemma}\label{lem:swaptest}
Assume \eqref{eq:spread} and \eqref{eq:unused}. There are absolute
\(b_2,\chi_2>0\) and \(C_2<\infty\) such that, for each unit matrix fixed
given \(F,\cM\), and all sufficiently large \(N\),
\begin{equation}\label{eq:swaptest}
 \Prob\{\av_i Z_{i,\pi(i)}<b_2\mid F,\cM\}\le C_2 e^{-\chi_2N}.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:spread}, the sum of \(Z\) over \([N]\times U_0\)
is at least \(\alpha_0 h_0^2N^2/4\). As \(R\cup C=[N]\) and
\(U_0=R\cap C\), symmetry bounds that sum above by twice the sum
over \(R\times C\). Put
\[
 d_0=\alpha_0 h_0^2/8,\qquad q_0=d_0/2,\qquad K=2/d_0,\qquad
 Z'_{ij}=\min(Z_{ij},K).
\]
The loss from truncation is at most \(N^2/K\) by \eqref{eq:l2}.
Thus \(\sum_{R\times C} Z'_{ij}\ge q_0N^2\).

\proofstep{Pair the positions}
Fix any completion \(\sigma:R\to C\). Pair the positions in \(R\)
uniformly at random, leaving a uniformly chosen singleton if necessary.
For a pair \(i,j\) define
\[
 L_{ij}=\max\big\{ Z'_{i,\sigma(i)}+Z'_{j,\sigma(j)},\,
                         Z'_{i,\sigma(j)}+Z'_{j,\sigma(i)}\big\}.
\]
Each distinct pair is used with probability at least \(1/N\).
Keeping only the second sum in the maximum, and omitting at most \(NK\)
from the same-position terms of the rectangle, gives an expected total
of at least \(q_0N-K\) for the \(L_{ij}\)'s.
Call a pair good if \(L_{ij}\ge q_0/2\).
The remaining pairs contribute at most \(Nq_0/4\), and each good pair at
most \(2K\). For large \(N\), the expected good count is at least
\(q_0N/(8K)\). Since the count is at most \(N/2\), the event \(E\) of
at least \(q_0N/(16K)\) good pairs has probability at least \(q_0/(8K)\).
This holds for every fixed completion.

\proofstep{Assign unordered targets}
Now condition on the pairing and the unordered target set for each pair,
and on the singleton target if present. By \eqref{eq:weights} the
orientations are conditionally independent, and each orientation has
probability at least
\[
                  p_*=\frac{(1/16)^2}{1+(1/16)^2}=\frac1{257}.
\]
The good pairs are already determined. If there are \(m'\) such pairs,
the probability of attaining the larger sum on fewer than \(p_*m'/2\)
of them is at most \(\exp(-p_*^2m'/2)\), by \eqref{eq:bd}.
Set
\[
 b_2=q_0^2p_* /(64K),\qquad \chi_2=q_0p_*^2/(32K).
\]
On \(E\), this many successes give a sum at least \(Nb_2\).
The already selected edges contribute nonnegative terms. If \(A_*\)
is the event in \eqref{eq:swaptest}, then, conditionally on \(F,\cM\),
\[
           \frac{q_0}{8K}\Prob(A_*)\le\Prob(A_*\cap E)
                              \le e^{-\chi_2N}.
\]
The lower bound conditions first on the completion. The upper bound
conditions first on the unordered targets. This proves the result with
\(C_2=8K/q_0\).
\end{proof}

The pairing in this proof is only a counting device. All measured
cross terms come from the original \(\pi\).

\section{The spectrum of the grouped equations}\label{sec:trace}

Let \(O_t=F_t/\sqrt n\). The two definitions of \(T\) give
\begin{equation}\label{eq:S}
 S_n=T^\T T
  =\sum_{t=1}^4 (O_t^\T\otimes I_2)
      \left(\bigoplus_{\text{groups in }t}M\right)
          (O_t\otimes I_2),\qquad 0\preceq S_n\preceq8I .
\end{equation}
The direct sum is placed in the original row positions.
We order all \(2n\) right singular values of \(T\) increasingly, counting
zeros. Sections~\ref{sec:trace} and~\ref{sec:root} prove the following criterion.

\begin{proposition}[Grouped spectral criterion]\label{prop:spectrum}
Consider a deterministic sequence of the maps in \eqref{eq:S} with
\(\nu_{t,n}\Rightarrow\nu_t\) and with the alternating traces specified
in \eqref{eq:alternating} below tending to zero at each fixed degree.
If \eqref{eq:ranks} holds, then for every fixed \(0<\delta<1\),
\begin{equation}\label{eq:spectral}
          \liminf_{n\to\infty}
          \sigma^{\uparrow}_{\lfloor\delta n\rfloor+1}(T)>0 .
\end{equation}
\end{proposition}

This conclusion permits a kernel of dimension \(o(n)\). The conditional
tests in Lemmas~\ref{lem:borrowtest} and \ref{lem:swaptest} address the
directions the spectral estimate leaves uncontrolled.

\subsection{Centering after Walsh conjugation}\label{sub:center}

In one block let \(C=C(k,M)\) be a noncommutative polynomial in \(M\)
and constant matrices \(I_k\otimes D\), with \(D\in\R^{2\times2}\).
Write \(B_{t,n}(C)\) for its blockwise evaluation followed by the
conjugation in \eqref{eq:S}. Products from the same block can be multiplied
before conjugation. Define the two-dimensional mean
\[
 \Phi_{t,n}(C)=\int\frac1k\sum_{a=1}^k C_{aa}\dd\nu_{t,n},\qquad
 C^\circ=C-I_k\otimes\Phi_{t,n}(C),
\]
where \(C_{aa}\) denotes a \(2\times2\) diagonal block.
Conjugation leaves the constant matrices unchanged.

For the rest of this section only, condition on the columns in \(S\),
the entire permutation and all auxiliary bits, for a fixed list entry.
The groups and the local matrices are then fixed. The unused column
labels are still independent uniform completions across the four blocks,
and their column signs are independent.

Remove the signs and the column permutations for now, and denote by
\(\widetilde B\) the result of conjugating the centered direct sum by
the standard normalized Walsh matrix. Write \(C^\circ_{\omega\omega'}\)
for its embedded blocks before conjugation. The diagonal blocks satisfy
\begin{equation}\label{eq:xor}
 \widetilde B_{\lambda\lambda}
   =\frac1n\sum_{a\ne0}(-1)^{\lambda\cdot a}D_a,\qquad
 D_a=\sum_{\omega+\omega'=a} C^\circ_{\omega\omega'} .
\end{equation}
Centering removes the term \(a=0\). Only pairs contribute to the
other terms.

Let \(m_{t,a}\) be the number of original edges that send
\((t,\omega)\) to \((t,\omega+a)\). Under the original uniform law of \(\pi\),
before conditioning, for \(a\ne0\) and \(l=\lceil\sqrt n\rceil\),
\[
 \Prob(m_{t,a}\ge l)\le\binom nl/(N)_l\le3^{-l}/l!.
\]
This follows by specifying \(l\) distinct images, before choosing the
matching. Except on an event of probability \(o(1)\), every one of the
\(4(n-1)\) counts is smaller than \(l\). On this common event, each
\(D_a\) contains at most \(2l\) nonzero summands and all together contain
at most \(n\). The local matrices have bounded norm for each fixed
polynomial. Parseval therefore gives
\begin{equation}\label{eq:deletion}
 \frac1n\sum_\lambda\fro{\widetilde B_{\lambda\lambda}}^2
        =\frac1{n^2}\sum_{a\ne0}\fro{D_a}^2=O_C(n^{-1/2}).
\end{equation}
Deleting the diagonal blocks preserves bounded operator norm and costs
\(O_C(n^{-1/4})\) in normalized Frobenius norm. By telescoping and
Cauchy\textendash{}Schwarz, the error in any normalized trace of a fixed-length
product is of the same order.

\subsection{Alternating traces}

Let \(\tau_n=(2n)^{-1}\Tr\). Call \(t\) the color of a factor from
block \(t\). For every fixed length \(l\ge1\), colors with
\(t_j\ne t_{j+1}\) for \(1\le j<l\), and fixed local polynomials,
we claim
\begin{equation}\label{eq:alternating}
   \tau_n\left(\prod_{j=1}^l B_{t_j,n}(C_j^\circ)\right)
                          \longrightarrow0
\end{equation}
in probability, uniformly over the list and both constructions.
The first and last colors may coincide. For each fixed degree it suffices
to treat the finite set of words generated by \(M\) and the four matrix
units of size two, with the latter tensored by \(I_k\).
Multilinearity then permits bounded combinations including coefficients
that are empirical means.

\begin{proof}[Proof of \eqref{eq:alternating}]
Fix the conditioning used in Section~\ref{sub:center}. Compress each
factor off the coordinates of \(S\) on both sides. The rank change
is \(O(s)\), so the normalized trace changes by \(O_l(s/n)\).
Delete the diagonal blocks by \eqref{eq:deletion}. All constants in
this argument may depend on the fixed words.

Expand the two internal indices at each step of the trace. Each step
of color \(t\) from original coordinate \(a\) to \(b\) uses an entry of
a bounded operator at \((\rho_t(a),\rho_t(b))\) multiplied by
\(\epsilon_{ta}\epsilon_{tb}\). These scalar matrices are compressions
between fixed internal coordinates and have bounded operator norm.
There are no loops. Fix a pattern of equalities among vertices of the
closed walk, and let \(v\) be the number of distinct vertices and \(v_t\)
the number incident to color \(t\). Expectation in the independent signs
forces every color to have even degree at every vertex. Except possibly
at the initial vertex, each vertex sees two distinct colors. Hence
\(\sum_t v_t\ge2v-1\).

For each nonempty connected component in one color, select a spanning
tree and one more edge. Such an edge exists by the even-degree condition.
Bound the other factors by constants. To bound the absolute sum, allow
all assignments of labels, including repetitions. Sum successively over
leaves of the selected graph. Each sum costs \(O(\sqrt n)\) by the
bounded row and column \(\ell_2\) norms. What remains is a cycle of length
\(j\ge2\), possibly a double edge. Its absolute sum is at most the product
of the Frobenius norms of the entrywise absolute matrices, transposed as
necessary, by the trace inequality. This costs \(O_l(n^{j/2})\).
The total for a color is \(O_l(n^{v_t/2})\). Averaging the actual
distinct assignments divides by \((n-s)_{v_t}\).
The four colors are independent given the selected columns, permutation
and bits. There are at most \(n^v\) original coordinate assignments.
The absolute value of the expected normalized trace for this pattern is
bounded by
\[
           O_l(n^{v-1-\sum_t v_t/2})=O_l(n^{-1/2}).
\]
There are only finitely many patterns. Restoring the two deletions gives
a conditional expectation tending to zero.

For concentration, return to the original product. A transposition of
two unexposed labels or one sign flip changes each affected conjugation
by a bounded-rank matrix of bounded norm. The normalized trace therefore
has bounded differences \(O_l(1/n)\). Applying \eqref{eq:bd} with deviation
\(n^{-1/4}\) gives a failure probability \(O_l(\exp(-c_l\sqrt n))\).
On the common event for the \(m_{t,a}\), this estimate is uniform in the
information conditioned on. Remove the conditioning and use
\eqref{eq:list}. This proves the claim at every fixed degree.
\end{proof}

\section{The limiting inverse and the critical rank bounds}\label{sec:root}

We prove Proposition~\ref{prop:spectrum} on a deterministic sequence as
in its hypotheses. We realize the limiting moments on a Hilbert space
and compute an inverse by eliminating orthogonal subspaces.

\subsection{A representation of the normalized partial trace}

For each color \(t\), let
\[
 \Phi_t(C)=\int\frac1k\sum_{a=1}^k C_{aa}\dd\nu_t,\qquad
 \cK_t=L^2(\nu_t;\R^k\otimes\R^k).
\]
The latter space is the direct sum over \(k=1,2\) with the corresponding
restrictions of \(\nu_t\). Let
\[
 o_t(k,M)=k^{-1/2}\sum_{a=1}^k e_a\otimes e_a,\qquad
 K_t=\cK_t\ominus\R o_t .
\]
The vector \(o_t\) has unit norm. On \(\cK_t\otimes\R^2\) let \(C(k,M)\)
act pointwise on the first \(\R^k\) and the final \(\R^2\), leaving
the second \(\R^k\) unchanged. Then
\begin{equation}\label{eq:partial}
 \ip{o_t\otimes x}{C(o_t\otimes y)}=x^\T\Phi_t(C)y .
\end{equation}
The second copy of \(\R^k\) implements the average of the diagonal
blocks, while the full group matrix acts before compression.

Define a real Hilbert space with unit vector \(o\) for the empty word,
\[
 \cH=\R o\ \oplus\
 \bigoplus_{l\ge1}\ 
 \bigoplus_{\substack{t_1,\ldots,t_l\\t_i\ne t_{i+1}}}
       K_{t_1}\otimes\cdots\otimes K_{t_l}.
\]
Write \(\cH_{\ne t}\) for the empty word and all words that do not
begin with \(t\), taking their closed span. The identification
\(\cH=\cK_t\otimes\cH_{\ne t}\) uses \(o_t\) for no initial letter.
On \(\cH\otimes\R^2\) define \(\widehat B_t(C)\) by the action in
\eqref{eq:partial}, leaving the intervening tail unchanged. Put
\[
 Jx=o\otimes x,\qquad
 \widehat M_t=\widehat B_t(M),\qquad
 \widehat S=\sum_t\widehat M_t,\qquad 0\preceq\widehat S\preceq8I .
\]
A factor centered with respect to \(\Phi_t\) sends words not beginning
with \(t\) to words with an added initial letter \(t\).
Thus an alternating product of centered factors of positive length
sends the root space \(J\R^2\) into its orthogonal complement.

For a general word first multiply adjacent factors of the same color,
then split each factor into its mean and its centered part. In any term
containing a mean, absorb the constant matrix into a neighbor in the
original order, reducing the number of factors. A word of constants
acts on the last \(\R^2\). Induction on length, convergence of the
polynomial means and \eqref{eq:alternating} give
\(\tau_n(S_n^l)\to\frac12\tr(J^\T\widehat S^lJ)\) for each \(l\).
For fixed \(z>0\), expand the inverse in powers of
\((8I-\widehat S)/(8+z)\), with the same geometric error bound for
the finite matrices. We obtain
\begin{equation}\label{eq:rootlimit}
 \tau_n((zI+S_n)^{-1})\longrightarrow\tfrac12\tr G_z,\qquad
 G_z=J^\T(zI+\widehat S)^{-1}J .
\end{equation}
Here and below the transpose of a Hilbert space map denotes its adjoint.
The notation \(G_z\) is reserved for the two-dimensional compression
in \eqref{eq:rootlimit}.

\subsection{Elimination by last letter}

\begin{lemma}\label{lem:inverse}
For \(z>0\) there are \(2\times2\) matrices \(0\preceq B_t\preceq2I\)
such that
\begin{align}
 G_z^{-1}&=zI+\sum_t B_t,\qquad A_t=zI+\sum_{j\ne t}B_j,\label{eq:AB}\\
 G_z&=\Phi_t\!\left[(I_k\otimes A_t+M)^{-1}\right],
                         \qquad t=1,\ldots,4. \label{eq:root}
\end{align}
\end{lemma}
\begin{proof}
Let \(\mathcal E(\Psi)=z\norm\Psi^2+\ip\Psi{\widehat S\Psi}\).
Under the constraint \(J^\T\Psi=x\) its minimum is \(x^\T G_z^{-1}x\).
Indeed the minimizing vector
\((zI+\widehat S)^{-1}JG_z^{-1}x\) is orthogonal to every zero-root
perturbation in the energy inner product. The same calculation applies
to any bounded positive operator with a strictly positive lower bound.

Write \(\cH(t)\) for the subspace of nonempty words ending in \(t\).
Operators act on the first letter. They can couple distinct last letters
only through the empty word. Define \(B_t\) by
\begin{align*}
 x^\T B_t x=\min_{\psi\in\cH(t)\otimes\R^2}\Big[
    z\norm{\psi}^2
    &+\ip{Jx+\psi}{\widehat M_t(Jx+\psi)}\\
    &+\sum_{j\ne t}\ip{\psi}{\widehat M_j\psi}\Big].
\end{align*}
The positive shift ensures a unique minimizer depending linearly on
\(x\). The zero trial vector gives \(0\preceq B_t\preceq2I\).
With \(x\) fixed, minimization over the four subspaces separates,
which proves \eqref{eq:AB}.

Next retain the root and the entire one-letter space \(K_t\) for a
fixed \(t\). Together these form a vector
\(f=o_t\otimes x+f_0\) with \(f_0\in K_t\otimes\R^2\).
The action of \(\widehat M_t\) preserves this space and there it is
the matrix field \(M\) of \eqref{eq:partial}. Each \(j\ne t\) contributes
\(x^\T B_jx\) from the words ending in \(j\). The other associated words
end in \(jt\). Removing their last letter identifies the corresponding
scalar Hilbert space with \(\cH(j)\otimes K_t\). In an orthonormal basis
of \(K_t\) every component reproduces the branch ending in \(j\), now
attached to the corresponding coefficient of \(f_0\). At the shortest
word \(jt\), removal of the initial \(j\) returns to the one-letter
space \(K_t\), just as removal from \(j\) returns to the root.
This gives the contribution \(\ip{f_0}{(I\otimes B_j)f_0}\).
The zero trial estimate bounds the squared norm of each minimizing
vector by \(2/z\) times the squared norm of its prescribed root.
The minimizing vectors are therefore square summable.

Thus the two contributions for each \(j\ne t\) together act by the
constant coefficient \(B_j\) on all of \(f\). Including the shift, the
remaining energy has pointwise operator \(I_k\otimes A_t+M\), with the
second group index unchanged. Its minimum with root value \(x\) still
equals \(x^\T G_z^{-1}x\). The compression formula at the start of the
proof and \eqref{eq:partial} give \eqref{eq:root}.
\end{proof}

\subsection{Excluding mass at zero}

\begin{proof}[Proof of Proposition~\ref{prop:spectrum}]
Let
\[
 P_z=zG_z,\quad R_t=zA_t^{-1},\quad \cR_t=I_k\otimes R_t,\quad
 D_t=z(I_k\otimes A_t+M)^{-1}=(\cR_t^{-1}+M/z)^{-1}.
\]
We have \(0\prec P_z\preceq R_t\preceq I\) and
\(0\prec D_t\preceq\cR_t\preceq I\).
By \eqref{eq:AB}\textendash{}\eqref{eq:root},
\begin{equation}\label{eq:balance}
   P_z=\Phi_t(D_t),\qquad
   I-P_z=\sum_t(I-R_t^{-1}P_z).
\end{equation}
The order of factors follows from \(B_tG_z=I-A_tG_z\).
Individual terms on the right need not be symmetric.

Suppose that \(P_z\to P_0\ne0\) along a sequence \(z\downarrow0\).
Take a further subsequence along which all \(R_t\) converge.
If \(P_0\) has rank two, each \(R_t\) is bounded below by a fixed
positive multiple of \(I\). Cyclicity of the trace yields
\[
 \tr(I-R_t^{-1}P_z)
 =\int\frac1k\Tr\left[I_{2k}-
   \big(I_{2k}+\cR_t^{1/2}M\cR_t^{1/2}/z\big)^{-1}\right]\dd\nu_t .
\]
For each fixed group the nonzero eigenvalues of the congruence
\(\cR_t^{1/2}M\cR_t^{1/2}\) stay away from zero since the limiting
change of coordinates is invertible and preserves rank. The integrand
tends to \(r(M)/k\) and is bounded by two. By bounded convergence and
\eqref{eq:ranks} the right side of the second identity in
\eqref{eq:balance} has limiting trace at least two. Its left side has
limiting trace strictly less than two.

\proofstep{A possible one-dimensional limit}
Suppose \(P_0=g_*ee^\T\), with \(\norm e=1\) and \(g_*>0\).
Take orthonormal eigenvectors \(e_z,u_z\) of \(P_z\) with
\(e_z\to e,\ u_z\to u\) and eigenvalues \(g_z\to g_*\),
\(\ell_z\to0\), respectively. Fix a color and omit its index.
In this moving basis let \(D_{ab}\) be the \(k\times k\) blocks of \(D\)
by coefficient direction. Define
\[
 Q_0(M)=\operatorname{proj}\{y\in\R^k:M(y\otimes e)=0\},
 \qquad \langle L\rangle=\int\frac{\tr L}k\dd\nu_t .
\]
The projection is measurable, as the limit of
\([I_k+j(I_k\otimes e)^\T M(I_k\otimes e)]^{-1}\) as \(j\to\infty\).
Set
\[
  m_0=\langle Q_0\rangle=1-\int r_e(M)/k\dd\nu_t,\qquad
  \epsilon_z=\langle(I_k-Q_0)D_{11}\rangle .
\]
Since \(\langle D_{22}\rangle=\ell_z\), pass to a common subsequence
with \(\sum_j\ell_{z_j}<\infty\). Positivity gives \(D_{22}\to0\)
almost everywhere for each of the four colors.
Moreover \(M^{1/2}DM^{1/2}\preceq zI\), by
\(M\preceq I_k\otimes A_t+M\).
Every accumulation point of \(D\), in fixed coordinates, thus has range
in \(\ker M\). Positivity and \(D_{22}\to0\) put the range in
\(\R^k\otimes e\) as well. In the first direction the limiting range
lies in \(\im Q_0\). Bounded convergence gives
\begin{equation}\label{eq:epsilon}
                   \epsilon_z\longrightarrow0 .
\end{equation}

\proofstep{The Schur complement in the moving basis}
Write
\begin{equation}\label{eq:schur}
 R=\begin{pmatrix}a&c'\\c'&b\end{pmatrix},\qquad
 d'=a-\frac{(c')^2}{b}=\frac1{e_z^\T R^{-1}e_z}\ge g_z,
\end{equation}
using \(R\succeq P_z\).
Compress \(D\preceq I_k\otimes R\) in the coefficient direction
\((1,-c'/b)\), then take the trace against \(Q_0\) and average.
Dropping the nonnegative last term gives
\[
 g_z-\epsilon_z-2(c'/b)\langle Q_0D_{12}\rangle\le d'm_0 .
\]
The identity \(\langle D_{12}\rangle=0\) holds because we are in the
eigenbasis of the mean \(P_z\). Cauchy\textendash{}Schwarz for the positive form
defined by \(D\) now yields
\begin{align}
 |\langle Q_0D_{12}\rangle|
   &=|\langle(I_k-Q_0)D_{12}\rangle|\notag\\
   &\le\sqrt{\epsilon_z\langle(I_k-Q_0)D_{22}\rangle}
     \le\sqrt{\epsilon_z b}. \label{eq:cancellation}
\end{align}
For the middle inequality one can sum the positive-form inequalities on
an orthonormal basis of \(\im(I_k-Q_0)\) and apply Cauchy\textendash{}Schwarz to the
resulting sum and integral. Since \((c')^2/b\le a\le1\), we get
\begin{equation}\label{eq:key}
                 g_z\le d'm_0+\epsilon_z+2\sqrt{\epsilon_z}.
\end{equation}
The bound still holds when \(b\) tends to zero much faster than
\(\epsilon_z\). The cancellation in \eqref{eq:cancellation} controls the factor
\(b^{-1}\) in the compression.

Restore the color index. Divide \eqref{eq:key} by \(d'_t\ge g_z\to g_*>0\)
and use \eqref{eq:balance} in direction \(e_z\). Equation~\eqref{eq:epsilon}
gives
\[
       1-g_*=\lim\sum_t(1-g_z/d'_t)
       \ge\sum_t\int r_e(M)/k\dd\nu_t\ge1 .
\]
This contradiction proves \(zG_z\to0\). The weak inequalities in
\eqref{eq:ranks} suffice.

\proofstep{Return to the finite spectrum}
If \eqref{eq:spectral} fails, along a subsequence at least
\(\lfloor\delta n\rfloor+1\) singular values are at most
\(\lambda_n\to0\). For every fixed \(z>0\),
\[
 z\tau_n((zI+S_n)^{-1})\ge\frac{\delta}2\,\frac{z}{z+\lambda_n^2}.
\]
Let \(n\to\infty\) by \eqref{eq:rootlimit}, then \(z\downarrow0\).
This contradicts \(zG_z\to0\) and proves the proposition.
\end{proof}

\section{A conditional net for small auxiliary readings}\label{sec:net}

We now use the two conditional tests. For clarity, the information
revealed in each step is listed in Table~\ref{tab:condition}. The
conditioning is removed after each estimate, before intersecting
the resulting high probability events.

\begin{table}[htbp]
\centering
\caption{Information fixed for a single entry of the list.}\label{tab:condition}
\small
\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}X p{.28\linewidth}@{}}
\toprule
Estimate & Fixed information & Randomness used\\
\midrule
Borrowing test & \(F\) and the orbit of \((\pi,\eta)\) & Relabelings inside classes\\
Matching test & \(F\) and the selected directed matching & Weighted residual bijection\\
Alternating trace & Columns in \(S\), \(\pi\) and both bit families & Other signs and labels\\
Large diagonal & \(F\) and the frame & Uniform \(\pi\)\\
\bottomrule
\end{tabularx}
\end{table}

Put \(b=\min(b_1,b_2)>0\), \(\chi=\min(\chi_1,\chi_2)>0\).
For the borrowing test require the hypotheses of Lemma~\ref{lem:borrowtest},
including the bounds in \eqref{eq:edges} for the current list entry.

For the matching test require those of Lemma~\ref{lem:swaptest}.
In each case these hypotheses and \(T\) are determined by the stated
information. For every fixed unit matrix
under the corresponding conditioning,
\[
 \Prob\{\av_i Z_{i,\pi(i)}<b\mid\text{fixed information}\}
 \le C_* e^{-\chi N},\qquad C_*=\max(1,C_2).
\]

\begin{lemma}[Net at an observed quantile]\label{lem:net}
There exist absolute \(r,\delta,\kappa>0\), with \(\delta,\kappa<1\),
such that with probability tending to one the following implication
holds simultaneously for all list entries and both constructions
satisfying the respective hypotheses. Set
\(\lambda=\sigma^{\uparrow}_{\lfloor\delta n\rfloor+1}(T)\).
If \(\lambda>0\), every unit matrix with canonical representative \(X\)
satisfies
\begin{equation}\label{eq:net}
 \frac{\norm{TX}_1}{\sqrt n}\le\lambda r\sqrt\kappa/8
                         \quad\Longrightarrow\quad Q(H)\ge b/4 .
\end{equation}
\end{lemma}
\begin{proof}
First fix \(0<r<\min(1,b/(8\sqrt2))\). Then choose \(\delta,\kappa\)
sufficiently small that for \(k=\lceil\kappa n\rceil\) and all large \(n\)
\[
           \binom{6n}k(1+32/r)^{k+\delta n}\le e^{\chi N/2}.
\]
This follows from \(\log\binom{6n}k\le k\log(6en/k)\).

Fix the conditioning. The value \(\lambda\) is now known.
When \(\lambda=0\) there is no assertion. Otherwise retain the \(k\)
largest absolute entries of \(TX\), putting the others to zero.
The discarded \(\ell_2\) norm is at most \(\norm{TX}_1/\sqrt k\),
since each discarded entry is at most \(\norm{TX}_1/k\) in absolute value.
Apply the pseudoinverse restricted to singular values at least
\(\lambda\), and add the subspace of right singular vectors with
singular values strictly below \(\lambda\). For each retained index set
the resulting subspace has dimension at most \(k+\delta n\), and every
candidate in \eqref{eq:net} is within \(r/8\) of its corresponding subspace.

By \eqref{eq:xbound} the projected candidates have norm less than two.
Use an \(r/8\)-net of the radius-two ball in each subspace.
Each original candidate is within \(r/4\) of a net point. For every
occupied neighborhood select one of its candidate representatives.
This gives an internal \(r\)-net of the stipulated size using only
the fixed information. All underlying random choices have finite sample
spaces, so selections can be made separately for every conditional
outcome.

A difference of two candidates in the same fiber has rank at most four.
For every permutation, a singular value decomposition and
Cauchy\textendash{}Schwarz give
\begin{equation}\label{eq:lip}
 \av_i |f_i^\T\Delta H f_{\pi(i)}|
 \le\norm{\Delta H}_*\le2\fro{\Delta H}
                \le2\sqrt2\,\fro{\Delta X}.
\end{equation}
The first inequality uses \(F^\T F=NI\) on both singular vectors, and
the last follows from \eqref{eq:repr}. The conditional test and the net
bound imply, except with conditional probability \(C_*e^{-\chi N/2}\),
that every candidate has \(\av_i Z_{i,\pi(i)}\ge b/2\).
Apply \eqref{eq:sums}, remove the conditioning, and sum over
\eqref{eq:list} and the two choices of equations.
\end{proof}

This order of steps is important. Lemma~\ref{lem:net} uses the actual
finite-sample quantile, with no prior lower bound on it.
Proposition~\ref{prop:spectrum} will bound the quantile away from zero
only along an appropriate subsequence.

\section{A large diagonal cannot nearly cancel itself}\label{sec:large}

We work directly with the uniform permutation, fixing \(F\) and a frame.
We first bound the number of permutations of a vector that can approach
a subspace of half the ambient dimension.

\begin{lemma}[Permutation and distance]\label{lem:distance}
Let \(V_0\subseteq\R^N\) have dimension at most \(N/2\), and let
\(a>0\), \(0<\zeta\le1/2\) be fixed. Suppose \(x\in\R^N\) has at least
\(\zeta N\) entries at least \(a\) and at least \(\zeta N\) entries at most
\(-a\). For sufficiently large even \(N\) and a uniform permutation
\(\sigma\),
\begin{equation}\label{eq:distance}
 \Prob\{\dist(\sigma x,V_0)\le(a\zeta/256)\sqrt N\}
                \le2e^{-c_\zeta N},\qquad
 c_\zeta=\min(\zeta^4/1024,\zeta^2/4096).
\end{equation}
\end{lemma}
\begin{proof}
Let \(P_0\) project onto \(V_0^\perp\).
Pair positions by a random uniform ordering, and assign the labeled values
of \(x\) to them in a second independent random ordering. For uniform
distinct \(i,j\), put \(b_{ij}=P_0(e_i-e_j)/\sqrt2\). Then
\[
 \E\norm{b_{ij}}^2
 =\frac{\tr P_0-\mathbf1^\T P_0\mathbf1/N}{N-1}
 \ge\frac{N/2-1}{N-1}.
\]
The squared length is at most one, hence exceeds or equals \(1/4\) with
probability greater than \(1/8\) for large \(N\). Independently, the two
values have opposite signs and magnitudes at least \(a\) with probability
at least \(2\zeta^2\). Call a pair good if both conditions hold.
The expected good count \(m'\) is at least \(N\zeta^2/8\).
Transposing two entries of either ordering changes at most two pairs.
By \eqref{eq:bd},
\[
              \Prob\{m'<N\zeta^2/16\}\le e^{-N\zeta^4/1024}.
\]

Condition on the position pairs and their unordered pairs of labeled
values. The remaining orientations are independent fair signs.
The unprojected unit difference vectors are orthogonal. Thus the
projected good vectors \(b_j\) satisfy \(\sum_j b_j b_j^\T\preceq I\).
Select \(k=\lfloor m'/16\rfloor\) successively, each with squared distance
at least \(1/8\) from the preceding span. Otherwise every good vector
would have squared projection at least \(1/8\) onto that span, contradicting
the trace bound by its dimension.

Apply Gram\textendash{}Schmidt in the selected order to obtain \(q_1,\ldots,q_k\)
and freeze the unselected orientations. The projected vector is a fixed
term plus \(\sum_{j=1}^k \varepsilon_j c_j b_j\), with
\(|c_j|\ge\sqrt2 a\).
Reveal the signs in reverse order. The \(q_j\) component depends on
the current and already revealed signs, with its two possible values
separated by at least \(2\sqrt2 a\sqrt{1/8}=a\). Its conditional probability
of lying in \([-a/4,a/4]\) is at most \(1/2\).

When \(m'\ge N\zeta^2/16\), we have \(k\ge N\zeta^2/512\) for large \(N\).
A total norm at most \((a\zeta/256)\sqrt N\) allows at most
\(N\zeta^2/4096\le k/4\) components outside that interval. The chance of
at least three quarters lying inside is at most \(e^{-k/8}\)
by \eqref{eq:bd}. Combining the two bounds proves \eqref{eq:distance}.
\end{proof}

\begin{lemma}\label{lem:large}
For each fixed \(0<\beta\le1\) there is a constant \(\gamma_\beta>0\)
such that, with probability tending to one, simultaneously for the
entire list and every unit matrix,
\[
                D(H)\ge\beta\quad\Longrightarrow\quad Q(H)>\gamma_\beta .
\]
\end{lemma}
\begin{proof}
If \(D(H)\ge\beta\), then at least a fraction \(\beta^2/8\) of positions
have \(|d_i|/h_i\ge\beta/2\), by Cauchy\textendash{}Schwarz and
\(\av_i(|d_i|/h_i)^2\le2\). One sign occurs on at least a fraction
\(\beta^2/16\) of all positions. If also \(Q(H)\le\beta^3/512\),
then by \eqref{eq:sums} at most a fraction \(\beta^2/32\) have
\(|d_i+d_{\pi(i)}|>\beta/4\). All remaining positions of that sign
give distinct partners of opposite sign and magnitude at least
\(\beta/4\). Thus both signs occur with magnitude at least \(\beta/4\)
on at least \(\zeta N\) positions each, where
\[
              \zeta=\beta^2/32,\qquad a=\beta/8,\qquad u=a\zeta/256 .
\]

\proofstep{Count candidate strings of each histogram}
Let \(V_0\) be the image of \(X\mapsto(d_i)_i\). Its dimension is at most
\(2n=N/2\). For an offset \(0\le t<1\), define the integer string
\[
      q_i=\operatorname{sgn}(d_i)\lfloor |d_i|/u+t\rfloor .
\]
We have \(\dist(uq,V_0)\le u\sqrt N\), and \(uq\) still has at least
\(\zeta N\) entries of each sign with magnitude at least \(a\).
Fix an integer histogram, and let \(T_0\) count the distinct strings
with that histogram. Uniform permutation of one string is uniform on
those \(T_0\) strings. If the sign and magnitude condition holds, then
Lemma~\ref{lem:distance} bounds the number also satisfying the distance
condition by \(2T_0 e^{-c_\zeta N}\). Otherwise there are no candidates.
These two conditions count all offsets at once.
Since \(\norm{w_i}\le\sqrt s\) and \(\norm{v_i}\le\sqrt{2N}\), the
number of possible histograms is at most
\((N+1)^{O_u(\sqrt{sN})}=\exp(o(N))\).

\proofstep{Count approximate sign reversals}
Fix \(0<\xi<1/20\). Among \(\lceil1/\xi\rceil\) equally spaced offsets
there is one for which at most a fraction \(4\xi\) of the
\(|d_i|/u+t\) are within \(\xi\) of an integer. For each position the bad
offsets lie in an interval modulo one of length \(2\xi\), so averaging
over the grid gives this assertion. If \(4Q(H)\le\xi^2 u\),
then at most another fraction \(\xi\) of positions have
\(|d_i+d_{\pi(i)}|>\xi u\). At every other position the quantized values
satisfy \(q_i=-q_{\pi(i)}\). Indeed, the comparison between \(d_i\) and
\(-d_{\pi(i)}\) crosses no jump of the signed quantizer. If it crosses
zero, both values quantize to zero away from a jump. Bounding each
exception by \(|d_i+d_{\pi(i)}|/u+2\) gives
\begin{equation}\label{eq:signsum}
                \sum_i|q_i+q_{\pi(i)}|\le11\xi N .
\end{equation}

The number of integer strings of total absolute value at most \(tN\)
is at most
\[
 \binom{N+l}l2^l\le e^{N\psi(t)},\quad l=\lfloor tN\rfloor,\quad
 \psi(t)=(1+t)\log(1+t)-t\log t+t\log2.
\]
This counts magnitudes by stars and bars and assigns at most \(l\)
signs. Choose \(\xi\) with \(\psi(11\xi)<c_\zeta/2\).
For fixed \(q\), each correction string in \eqref{eq:signsum} determines
at most one rearranged string. The random rearrangement places mass
\(1/T_0\) on each. Thus the union bound for one histogram costs at most
\[
       \big(2T_0e^{-c_\zeta N}\big)
           \frac{e^{N\psi(11\xi)}}{T_0}\le2e^{-c_\zeta N/2}.
\]
Sum over histograms and the list. The proof gives
\(\gamma_\beta=\min(\beta^3/512,\xi^2u/4)\).
\end{proof}

\section{A single constant for all the fibers}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper estimate was proved in Section~\ref{sec:geometry}. We first
prove the lower estimate on the finite frame nets in \eqref{eq:list}.
Suppose that no positive constant works with probability tending to one.
For each integer \(j\ge1\) the event that a unit matrix in a net fiber has
\(Q(H)<1/j\) then has positive limsup probability. This probability
may depend on \(j\).

For fixed \(j\), intersect the following events.
\begin{enumerate}[(i)]
\item The linear spread bound, the simultaneous rank bound
\eqref{eq:rank} and the bound on all \(m_{t,a}\) in
Section~\ref{sub:center} hold.
\item The counts in Lemma~\ref{lem:relative} (with the stated errors)
and \eqref{eq:candidates} (within \(O(n^{-1/4})\) after normalization)
hold for all entries. So do \eqref{eq:unused} and the implication of
Lemma~\ref{lem:net} whenever its hypotheses hold.
\item Every centered alternating trace on the finite word list with
length and total degree at most \(j\) has absolute value at most \(1/j\)
for every entry and construction. Lemma~\ref{lem:large} holds for
\(\beta=1,1/2,\ldots,1/j\).
\end{enumerate}
Each fixed intersection has probability tending to one. In particular,
the global events in (i) are paid for only once. All conditional estimates
in (ii) and (iii) have been integrated over their respective conditioning
variables. Choose \(n_j\) strictly increasing and an outcome in this
intersection with a unit matrix \(H_j\) satisfying \(Q(H_j)<1/j\).
This uses the positive limsup for each \(j\) separately. It requires
no common positive lower bound on those probabilities.
By (iii), for each fixed integer \(l\) eventually \(D(H_j)<1/l\).
Hence \(D(H_j)\to0\).

Pass to weak limits of the four projected laws as in
Lemma~\ref{lem:directions}. If \(\alpha<1/2\), use the classifications
of Section~\ref{sub:borrow}, with \(\varepsilon\to0\). Otherwise use those
of Section~\ref{sec:match}. In either case the chosen classifications
were already included in the simultaneous bounds. Extract a further
subsequence of convergent group laws. The counts \eqref{eq:borrowranks}
or \eqref{eq:compmatch} together with Lemma~\ref{lem:directions}
give \eqref{eq:ranks}. The alternating traces vanish at every fixed
degree by (iii). Proposition~\ref{prop:spectrum} gives
\(\liminf\lambda>0\) along this subsequence for the fixed \(\delta\)
of Lemma~\ref{lem:net}. On the other hand, \eqref{eq:smallT} implies
\(\norm{TX}_1/\sqrt n\to0\). The appropriate conditional test hypotheses
are eventually satisfied, and \eqref{eq:net} yields \(Q(H_j)\ge b/4\),
a contradiction.

There is therefore a common constant \(c_*>0\) on the frame nets.
For any allowed unit matrix keep its canonical \(X\) and replace \(V\)
by a net frame \(V'\) at distance at most \(1/n\).
The resulting \(H'\) lies in a net fiber, and \(H-H'\) is a sum of two
symmetric products of rank at most two each. By \eqref{eq:repr} and
\eqref{eq:xbound},
\[
 \fro{H-H'}\le\fro{V-V'}\,\fro X\le\sqrt2/n,\qquad
 Q(H-H')\le\sqrt2/n.
\]
By homogeneity, \(Q(H')\ge c_*\fro{H'}\) even if the retained \(X\)
is not its canonical representative. Thus
\[
        Q(H)\ge c_*(1-\sqrt2/n)-\sqrt2/n\ge c_*/2
\]
for all sufficiently large \(n\). Take \(c=c_*/2\). The event in the
theorem depends only on \(F,\pi\). The auxiliary bits may therefore be
integrated out, giving the asserted probability under the original law.
\end{proof}

\subsection{Scope of the bound}

The constant is existential. The support rate follows from the
simultaneous rank estimate and the size of the classification list.
The proof gives neither an optimal rate nor a bound for all planes with
\(s=n\). Formula~\eqref{eq:cost} accounts for forming the labels.
A fast stable decoder remains open for this ensemble.

The model is a finite-dimensional bilinear interface. The measurements
factor through \(G(u,v)\) and preserve the exchange and rescaling
ambiguities described in Section~\ref{sec:geometry}. Two circuits that
evaluate the same factors through different internal copies produce
identical readings. The theorem controls differences in the measured responses.
The readings alone cannot distinguish those internal implementations.

\appendix

\section{A uniform linear estimate for two complete Walsh blocks}\label{app:linear}

We supply the proof of Lemma~\ref{lem:spread}. It suffices to find an
absolute \(\alpha_1>0\) such that, with probability tending to one,
\begin{equation}\label{eq:twospread}
 \tfrac12\sum_{t=1}^2\av_\omega |(F_t x)_\omega|
                        \ge\alpha_1\norm x\qquad(x\in\R^n).
\end{equation}
The four-block conclusion then holds with \(\alpha_0=\alpha_1/2\).
One block alone takes a normalized row to a vector with mean absolute
value \(1/\sqrt n\).

\subsection{Control of sparse vectors by character selection}

Fix \(\eta=1/4096,\ \zeta=\eta/8,\ l_1=1/8,\ l_2=1\).
We will choose a sufficiently small absolute \(\rho\in(0,1/2)\).
For a unit vector with \(k\le\rho n\) nonzero coordinates, sort the
support by decreasing absolute value, resolving ties by index. Group
the sorted coordinates using endpoints
\[
 k_0=0,\quad
 k_i=\min\{k,\max(k_{i-1}+1,\lceil(1+\eta)k_{i-1}\rceil)\},\qquad
 b_i=(k_i/n)^\zeta .
\]
Within each group process the coordinates in their original index order.
Approximate the vector of each group by an internal \(b_i\)-net of
the unit ball in that group, and denote the concatenated approximation
by \(z\). Each group of \(z\) has norm at most one. The prefix choices
are retained throughout.

Fix a grouped support, its net points and all signs.
In each block independently expose the labels in the prescribed order,
keeping a vector \(z'\) of entries retained so far, initially zero.
In block \(t\), put \(l=l_t\) and
\[
 C_t(y)=\av_\omega\cos(l(F_ty)_\omega),\quad
 g_\omega=\sin(l(F_tz')_\omega),\quad
 \widehat g(a)=\av_\omega(-1)^{\omega\cdot a}g_\omega .
\]
For a coordinate \(j\) of group \(i\), skip it when
\(|\widehat g(\rho_t(j))|>b_i/\sqrt{k_i}\), and otherwise retain it.
The decision uses only previously exposed information and the current
label. Parseval bounds the number of labels exceeding the threshold by
\(k_i/b_i^2\). The conditional skip probability is at most
\(2(k_i/n)^{1-2\zeta}\). A retained entry satisfies
\[
 C_t(z'+z_je_j)=C_t(z')\cos(lz_j)
           -\epsilon_{tj}\widehat g(\rho_t(j))\sin(lz_j).
\]
The sum of the absolute errors from the last term in a group is at most
\(l b_i\), by Cauchy\textendash{}Schwarz on its net vector.

\proofstep{All grouped prefixes simultaneously}
For a possible endpoint \(h\) the preceding endpoints are determined
by the growth rule, allowing truncation at \(h\). The sum of the endpoints
is at most \((2+1/\eta)h\), by a geometric series before the last group.
Choose the support and then its nested subsets of preceding sizes.
The total number including the net points is at most
\begin{equation}\label{eq:pref}
 (en/h)^h\,2^{(2+1/\eta)h}
    \exp\{h\log3+\zeta h(\log(n/h)+1)\}.
\end{equation}
Here the \(i\)-th net has size at most
\((3/b_i)^{k_i-k_{i-1}}\), and
\(\sum_i(k_i-k_{i-1})\log(n/k_i)\le\int_0^h\log(n/t)\dd t\).
No internal order of a group has to be encoded.

For fixed choices in \eqref{eq:pref}, the chance of more than
\((1+\eta)h\) skips across the two blocks is bounded by
\[
                    4^h[2(h/n)^{1-2\zeta}]^{(1+\eta)h}.
\]
Indeed one may specify the skipping exposures and multiply the successive
conditional upper bounds. Since
\((1+\eta)(1-2\zeta)-(1+\zeta)>\eta/2\), for small enough \(\rho\)
the product with \eqref{eq:pref} is at most
\(\exp(-(\eta/4)h\log(n/h))\). Its sum over \(1\le h\le\rho n\)
is \(o(1)\), as seen by splitting at \(\sqrt n\). The estimate holds
conditionally on arbitrary signs.

Let \(I_t\) be the retained set for the chosen approximation in block
\(t\). For any prefix of length \(j\) in the true decreasing order,
the endpoint of its group is at most \((1+\eta)j\).
Thus the number of skips in that prefix, counted over both blocks, is
at most \((1+\eta)^2 j\) on the common good event. Summation by parts
against the true squared coefficients gives
\begin{equation}\label{eq:skips}
               \sum_{t=1}^2\norm{x_{I_t^c}}^2\le(1+\eta)^2.
\end{equation}

\proofstep{Transfer from net points}
For \(w=x_{I_t}\), set \(P_l(w)=\prod_j\cos(lw_j)\).
Both \(C_t\) and \(P_l\) are \(l\)-Lipschitz in Euclidean norm,
by block isometry for the first and the independent-sign expectation
of a cosine for the second. The total error on retained net points
is at most \(l\sum_i b_i\) by the recurrence, and
\(\norm{x_{I_t}-z_{I_t}}\le\sum_i b_i\). Consequently
\begin{equation}\label{eq:cosines}
 |C_t(w)-P_l(w)|
 \le3\rho^\zeta\big(1+[1-(1+\eta)^{-\zeta}]^{-1}\big)
 \le\eta^2/10^5 ,
\end{equation}
after reducing \(\rho\) once more. The endpoint growth rule bounds the
sum of \(b_i\) by the displayed geometric series.

\proofstep{Recover the absolute mean}
First suppose \(a=\norm{x_{I_1}}^2\ge\eta\). Put \(w=x_{I_1}\),
\(z'=F_1w\), \(y=F_1x\), \(l=1/8\). The function
\(D_0(t)=t^2/2-1+\cos t\) lies between zero and \(t^4/24\)
and is at least \(t^2/4\) for \(|t|>3\).
An independent-sign sum with coefficients \(w\) has second moment \(a\)
and fourth moment at most \(3a^2\). Its scaled cosine expectation is
\(P_l(w)\), and \(\av_i(z'_i)^2=a\). Compare the two averages of
\(D_0\) at scale \(l\) using \eqref{eq:cosines}. We obtain
\[
 \av_i(z'_i)^2\ind_{\{|z'_i|>24\}}
   \le l^2a^2/2+4\eta^2/(10^5l^2)<a^2/64.
\]
By orthogonality and Cauchy\textendash{}Schwarz, \(a=\av_i z'_i y_i
\le24\av_i|y_i|+a/8\).
If \(a<\eta\), \eqref{eq:skips} gives
\(\norm{x_{I_2^c}}^2\le4\eta\).
Using \(1-\cos t\le|t|\), \(\cos t\le e^{-t^2/2}\) for \(|t|\le1\),
and \eqref{eq:cosines} with \(l=1\) yields
\[
 \av_i |(F_2x)_i|\ge
      1-e^{-(1-4\eta)/2}-\eta^2/10^5-2\sqrt\eta>1/4 .
\]
Both cases give at least \(\eta/64\) for the two-block mean in
\eqref{eq:twospread} on sparse unit vectors.

\subsection{Concentration for independent signs}

Let \(\Delta_j f\) denote the difference made by flipping one of
a family of independent uniform signs. If
\(\sum_j(\Delta_j f)^2\le v\) pointwise, then for \(r>0\)
\begin{equation}\label{eq:cube}
                   \Prob\{f-\E f\ge r\}\le 2e^{-r^2/(2v)}
\end{equation}
for \(v>0\). Here is a proof for this form of the estimate.
For \(Z>0\) write
\(\Ent Z=\E[Z\log Z]-\E Z\log(\E Z)\). The conditional decomposition
of entropy and convexity of \((s,t)\mapsto s\log(s/t)\) give
\(\Ent Z\le\sum_j\E\Ent_j Z\), where \(\Ent_j\) averages over sign \(j\).
Indeed, split off the first sign, express the entropy as
\(\E\Ent_1 Z+\Ent_{-1}(\E_1 Z)\), use convexity to move \(\E_1\)
outside the second entropy, and iterate.
For two values \(A,B>0\), Jensen's inequality and the logarithmic mean
bound give
\[
 \Ent_j Z\le (A-B)(\log A-\log B)/4
 \le (A+B)(\log A-\log B)^2/8 .
\]
The latter follows by integrating \(A^tB^{1-t}\le tA+(1-t)B\)
over \(0\le t\le1\).
For \(Z=e^{\lambda f}\) it follows that
\(\Ent Z\le(\lambda^2v/4)\E Z\).
With \(\psi(\lambda)=\log\E e^{\lambda f}\), this reads
\((\psi(\lambda)/\lambda)'\le v/4\) for \(\lambda>0\).
Integration from zero and the exponential moment bound give
\(e^{-r^2/v}\) for the upper tail, implying \eqref{eq:cube}.

\subsection{A net chosen from the first block}

Take \(k=\lfloor\rho n\rfloor\), \(s_0=\eta/256\). Let \(\sigma_k(x)\)
be the distance to the nearest vector supported on at most \(k\)
coordinates. For a unit \(x\) with \(\sigma_k(x)<s_0\), apply the
sparse estimate to the \(k\) largest coordinates, then use isometry
for the tail. The two-block mean is at least
\(\sqrt{1-s_0^2}\,\eta/64-s_0>\eta/128\).

Take \(a=s_0^2/8\) and choose a sufficiently small constant
\(\alpha_1\le\min(s_0^2/16,\eta/128)\). Failure of \eqref{eq:twospread}
forces each block mean to be at most \(2\alpha_1\) on a unit vector.
Since \(\norm{F_1x}_1/n\ge1/\sqrt n\), we can assume that
\(2\alpha_1\sqrt n\ge1\). Fix the first block. Consider the unit vectors
with \(\sigma_k(x)\ge s_0\) and \(\norm{F_1x}_1/n\le2\alpha_1\).
By \(x=F_1^\T F_1x/n\), each is a convex combination of zero and the
rows of \(F_1\) scaled by \(\pm2\alpha_1\). The mean of
\(h=\lceil16\alpha_1^2n/a^2\rceil\) independent samples from this
combination has expected squared error at most
\(4\alpha_1^2n/h\le a^2/4\). Enumerate multisets of \(h\) choices
and select a candidate in each nonempty ball of radius \(a/2\) around
a sample mean. This gives an internal \(a\)-net \(\cN\).
Since \(h/n\le16\alpha_1^2/a^2+4\alpha_1^2\), we can fix \(\alpha_1\)
so small that
\[
       \log|\cN|\le h\log\!\left(\frac{e(2n+h)}h\right)
                          <s_0^4\rho n/8192
\]
whenever the candidate set is nonempty.

For each net point \(x\), condition on the labels in the second block
and the signs of the \(k\) largest absolute coefficients of \(x\).
The remaining signs are independent. Write
\(g=\sin(F_2x)\), \(f=\av_i\cos((F_2x)_i)\).
The conditional expectation of \(f\) is at most \(e^{-s_0^2/2}\)
because the unexposed coordinates have squared norm at least \(s_0^2\)
and each contributes its cosine factor. Taylor's inequality for a
single flip gives
\[
 |\Delta_j f|\le2\big(|x_j|\,|\widehat g(\rho_2(j))|+x_j^2\big),
 \qquad \sum_{j\text{ unexposed}}(\Delta_j f)^2\le16/k ,
\]
using \(|x_j|\le1/\sqrt k\), distinct labels and Parseval.
If the two-block bound fails outside the sparse neighborhood, one
center has \(\av_i|(F_2x)_i|\le2\alpha_1+a\), and hence
\(f\ge1-2\alpha_1-a\ge\E f+s_0^2/8\) conditionally.
By \eqref{eq:cube} this costs at most \(2e^{-s_0^4 k/2048}\) for a
fixed center. Since \(k\ge\rho n/2\) eventually, the union bound over
the first-block net tends to zero. This proves \eqref{eq:twospread}
and Lemma~\ref{lem:spread}.

\section{Finite certificates and counterexamples}\label{app:examples}

\subsection{Integer lower bounds for the actual readings}

The calculations use fixed column labels, signs and directed permutations
for two instances of sizes 32 and 64. The underlying arrays, auxiliary
streams and verification programs are not included with this article.
At both sizes \(s_n=2\).
The selected planes below have support five or eight. Their guarantees
come from separate finite certificates. We use coordinates numbered from
one in the paper. Table~\ref{tab:fibers} specifies four planes. In each
row let \(g,h\) be the indicator vectors of the indicated sets. Scaling
either vector leaves the plane unchanged.

\begin{table}[htbp]
\centering
\caption{Certified bounds on entire fibers. The ranks are for the diagonal
map and for borrowing at exact zeros with fixed auxiliary streams.}
\label{tab:fibers}
\small
\begin{tabular}{@{}c l l r r r r@{}}
\toprule
\(n\) & \(\supp g\) & \(\supp h\) & Active & Diag. & Borrow & \(Q/\fro H\) lower bound\\
\midrule
32 & \(4,9,12,31\) & \(1\) &128&60&60& \(3/256\)\\
32 & \(4,9,12,31\) & \(6,7,16,20\) &56&53&63& \(3/256\)\\
64 & \(1,2,24,58\) & \(3\) &256&127&127& \(7/512\)\\
64 & \(7,14,34,58\) & \(1,2,3,4\) &246&127&127& \(6/512\)\\
\bottomrule
\end{tabular}
\end{table}

Write \(A_0\) for the matrix of the \(8n\) actual rows. For
\(H=g\odot x+h\odot y\) with \(g\perp h\), put
\[
 R_0=[\diag(A_0g)A_0,\ \diag(A_0h)A_0],\qquad
 W_0=\begin{pmatrix}
   \norm g^2 I+gg^\T&hg^\T\\
   gh^\T&\norm h^2 I+hh^\T
 \end{pmatrix}.
\]
For \(\xi=(x^\T,y^\T)^\T\), the signed readings are \(R_0\xi\)
and \(2\fro H^2=\xi^\T W_0\xi\).
Set one coordinate of \(x\) where \(h\) is nonzero to zero. This removes
the representation kernel \(\R(h,-g)\) without losing a matrix in the
fiber. Restrict the two matrices accordingly. Fraction-free elimination
verifies all leading principal minors of \(W_0\) and
\(2R_0^\T R_0-\mu^2W_0\) are positive for \(\mu=3,3,7,6\), respectively.
Thus \(8n Q(H)=\norm{R_0\xi}_1\ge\norm{R_0\xi}_2\ge\mu\fro H\).
An independent verification uses orthogonal symmetric basis matrices
for the fiber, with diagonal Gram matrix \(D\). In that basis denote
the measurement matrix by \(R_1\).
The verifier proposes an integer matrix \(K\) and checks exactly that
\(2^{76}(R_1^\T R_1-\mu^2D)-KK^\T\) is strictly diagonally dominant with
positive diagonal. Either certificate proves the bounds in the last
column using only the actual readings.

\begin{example}[A unit matrix missed by the diagonal and borrowing maps]
\label{ex:actual}
In the first row of Table~\ref{tab:fibers}, normalize
\(g=(e_4+e_9+e_{12}+e_{31})/2\), take \(h=e_1\), and set
\(H=g\odot(e_9-e_4)\). Here \(\fro H=1\) and every \(d_i\) is zero
by Proposition~\ref{prop:bad}. Every position is active, so borrowing
adds nothing. The 256 actual readings consist of 37 values \(+1\),
37 values \(-1\) and 182 zeros. In particular,
\[
                         Q(H)=37/128 .
\]
In the same instance, mark \(f_i^\T g\ne0\) and apply
Definition~\ref{def:match} using the fixed auxiliary streams for matching. This selects 13 edges, of which 11 detect \(H\).
The diagonal rank increases from 60 to 63 with these additional
equations. This finite test applies the matching rule at a critical
direction to check the algebra. It imposes no extra measurements.
\end{example}

\begin{table}[htbp]
\centering
\caption{Fixed permutations, first plane of each size in Table~\ref{tab:fibers}.
The matching uses fixed auxiliary streams.
Costs include both inputs.}
\label{tab:cost}
\small
\begin{tabular}{@{}r r r r r r r r@{}}
\toprule
\(n\)&Seed& Selected & Diag. & With pairs & Actual & Products & Additions\\
\midrule
32&251284&13&60&63&63&256&2034\\
64&4218721&16&127&127&127&512&4654\\
\bottomrule
\end{tabular}
\end{table}

The two covers have 65 and 130 vertices. The four smaller sign counts
are \((13,12,11,12)\) and \((29,31,26,27)\), respectively.
Equation~\eqref{eq:cost} gives the additions and subtractions in
Table~\ref{tab:cost}. The code constructs the actual ternary rows and
the binary input circuit separately. It checks the coefficient of every
input in each linear form, allowing the fixed orientation and label order
from Proposition~\ref{prop:gates}.

\subsection{A discrete grid and a real box}

The next two examples concern other ternary row families. They distinguish
failures of the observations themselves from failures of auxiliary
equations in Example~\ref{ex:actual}.

For ternary inputs the only nonzero reciprocal rescalings preserving
two nonzero ternary factors are simultaneous sign changes. With
\(b=3^m-1\), the \(b^2\) ordered nonzero pairs form
\((b^2+2b)/4\) orbits under simultaneous sign and exchange. Exchange
and negative exchange each fix \(b\) pairs. Including the zero response
gives 21 and 183 classes in dimensions two and three, respectively.
Enumerating the 81 input pairs in dimension two with rows
\(e_1,e_2,e_1+e_2\), and the 729 pairs in dimension three with rows
\[
          e_1,\quad e_2,\quad e_1-e_3,\quad e_2-e_3,\quad e_1+e_2+e_3,
\]
gives exactly these classes. The five-row map fails to distinguish two
responses in the real unit box. The pairs
\[
 \big((1,0,-1/3),(0,-1,1/3)\big),\qquad
 \big((0,0,1),(0,0,-4/9)\big)
\]
both give \((0,0,-4/9,-4/9,-4/9)\), although their symmetric responses
have different \((1,2)\) entries.

\subsection{A collision with two positive and two negative eigenvalues}

In dimension eight take the eight coordinate rows followed, in order,
by the 20 rows below. Each string is a vector, with \(\mathtt{+}\)
and \(\mathtt{-}\) denoting \(1\) and \(-1\). Read across each line.
\begin{center}
\small\ttfamily
\begin{tabular}{@{}lllll@{}}
00+0+000&0-00+000&0+000-00&000+0+00&000+00+0\\
000000++&00+++0+0&0+-----0&0+----0+&++----0+\\
++000-++&+000+-++&-00+-+0-&-+0+-00-&-+++-00-\\
-+++-0+0&+--0++-0&00-+0+--&++-+0000&--+-00++\\
\end{tabular}
\end{center}
Take
\[
 u=e_2+e_6,\qquad v=-e_3-e_7+e_8,\qquad
 u'=e_3-e_5,\qquad v'=-e_4 .
\]
Both pairs give 20 initial zeros followed by
\((-1,-1,-2,-2,0,1,1,1)\).
Yet \(H=G(u,v)-G(u',v')\) satisfies \(2H_{23}=-1\) and
\(\fro H=2\). The four factors have Gram determinant ten, hence are
independent. Congruence with two signed symmetric product blocks gives
\(i_+(H)=i_-(H)=2\). This is a collision of that 28-row design on
admissible factors. The input plan uses 20 gates on each side.

\section{Checks of the conditional and spectral arguments}\label{app:checks}

\subsection{Conditional permutations and truncated moments}

A seven-vertex enumeration for the borrowing rule partitions
\(7!\,2^3=40\,320\) states into \(5\,740\) orbits. It performs
\(241\,080\) endpoint checks, one for each orbit and ordered pair of
distinct vertices. It also exhibits a change of the equations when the
bits are left behind during relabeling.
For the matching rule, Table~\ref{tab:checks} reports enumerations on
eight vertices. The second partition is a test with more incidences
per block. The two enumerations count \(2\cdot8!\,2^8=20\,643\,840\)
states, aggregating irrelevant bits with their exact probability weights.
The fourth column counts each exchange of two remaining targets once.
The smallest conditional probability is attained in both tests.
A separate enumeration on 16 positions gives the distribution in
Example~\ref{ex:conditional}.

\begin{table}[htbp]
\centering
\caption{Direct checks of the residual law \eqref{eq:weights}.
The third column counts matchings with nonuniform residual law.}
\label{tab:checks}
\small
\begin{tabular}{@{}l r r r r@{}}
\toprule
Partition & Matchings & Nonuniform & Exchanges & Minimum\\
\midrule
Four blocks of two &81&80&\(1\,137\,792\)&\(1/257\)\\
Two blocks of four &289&285&\(1\,924\,608\)&\(1/257\)\\
\bottomrule
\end{tabular}
\end{table}

For each of two eight-column restrictions the code checks all 255
nonempty subsets and all \(8!\) orders of the greedy scan, for a total
of \(645\,120\) prefixes. Each restriction also supplies \(6\,560\)
nonzero ternary directions, tested at nine truncation thresholds in
each of four blocks. This gives \(472\,320\) scalar checks. The code
also checks the two-dimensional moments and the Parseval identity
\eqref{eq:deletion} before its upper estimate.

\subsection{Critical equality and the moving direction}

The following examples test the local spectral argument with abstract
positive matrices. They do not purport to realize entire random designs.
For two colors take the same two-position projection
\[
          M=\tfrac12\begin{pmatrix}I&J_0\\J_0&I\end{pmatrix},
                 \qquad J_0=\diag(1,-1).
\]
Set the other two colors to zero. The total rank sum in \eqref{eq:ranks}
is two, and the directional sum at \(e=(1,0)^\T\) is one.
For every other direction the latter sum is at least one.
For each nonzero color the partial trace of the projection is \(I/2\).
The scalar solution of \eqref{eq:AB}\textendash{}\eqref{eq:root} in this symmetric
case has
\[
 a_z=\tfrac12(z+\sqrt{z^2+2z}),\qquad
 G_z=\tfrac12\left(a_z^{-1}+(a_z+1)^{-1}\right)I
     =\frac{I}{\sqrt{z^2+2z}} .
\]
Thus the compression of the inverse diverges while \(zG_z\to0\).
The argument requires the latter limit alone.

For a direct check of \eqref{eq:schur}\textendash{}\eqref{eq:key}, put
\[
 R=\begin{pmatrix}1/2&t/4\\t/4&t^2/2\end{pmatrix},\quad
 z=t^4,\quad
 L=\tfrac12\begin{pmatrix}
  0&1&0&0\\0&0&1&1\\0&1&1&0
 \end{pmatrix},\quad M=L^\T L .
\]
Use the leading spectral projection of the partial trace of
\(D=(I_2\otimes R^{-1}+M/z)^{-1}\) for the moving direction. For
\(t=2^{-k}\), \(k=4,8,16,32,64,96\), exact arithmetic gives
\(b\le t^2\), \(a-d'\ge1/16\), \(\epsilon_z\le16t^4\) and
\(\abs{g_z/d'-1/2}\le4t\), with nonzero mixed contributions canceling
between the positions. Here the symbols refer to this local compression.

A fixed-basis check illustrates the size of the correction.
Use the same \(R,z\) with \(M=\diag(0,1,1,0)\). In the given coordinates
the off-diagonal entry \(t/4\) tends to zero, yet
\[
     \frac{(t/4)^2}{t^2/2}=\frac18,\qquad d'=\frac12-\frac18=\frac38 .
\]
For \(k=2,4,8,16,32\) the program verifies the compressed inequality
while retaining the mixed mean in these fixed coordinates.

A separate finite-branch test gives each color one two-position group.
The scalar group space has dimension four, with a three-dimensional
complement to the root. Keep one color at the root and extend each of
the four scalar components by one generation of the other three colors.
Including the coefficient space, the dimension is
\(2\cdot4(1+3\cdot3)=80\). For four choices of retained color and two
positive shifts, direct rational inversion and branch elimination give
identical root blocks. The test checks that the relevant local matrices
do not commute in all eight cases.

\clearpage
\subsection{Computational procedure}

The verification program \texttt{verify\_all.py} checks the manifest,
regenerates the fixed choices, compares seven complete outputs and runs
two independent checks. We used Python 3.12.16, NumPy 2.3.5 and
SymPy 1.14.0. The checks run on a CPU and require no network access.

In each size the generator draws four column permutations, a rectangular
array of signs and a single directed permutation. The saved arrays
specify the instances independently of the generator. The auxiliary
streams for borrowing and matching are separate. The code uses
zero-based indices internally. The tables use one-based coordinate
indices, while Example~\ref{ex:conditional} states its zero-based convention.

The finite calculations verify individual identities, examples and
certificates. They supply no estimate of the absolute constant or of
the onset of the high probability regime in Theorem~\ref{thm:main}.

\section*{AI assistance and authorship}
\phantomsection\addcontentsline{toc}{section}{AI assistance and authorship}

OpenAI's ChatGPT and Codex assisted with mathematical development,
including the search for proofs and counterexamples, the preparation
and checking of arguments, the design and execution of verification
programs, the literature checks, and the writing and typesetting of
this article. Separate AI-assisted checks used independent implementations
for several finite examples. These checks were internal.
Rui Hao has authorized public posting of this version on Hexagon. The
author has checked and understood the overview and the statements of the
main results but has not verified all the proofs.

\begingroup
\small
\phantomsection
\endgroup
\end{document}